\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=154mm,textheight=237mm,headsep=6mm,footskip=10mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,72,103}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Slope inequalities and sharp Miyaoka--Yau bounds in positive characteristic}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{rem}[thm]{Remark}
\newtheorem{ex}[thm]{Example}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\newcommand{\FF}{\mathcal F}
\newcommand{\EE}{\mathcal E}
\newcommand{\LL}{\mathcal L}
\newcommand{\kk}{\overline K}
\newcommand{\ch}{\chi(\OO_S)}
\newcommand{\Ksq}{K_S^2}
\newcommand{\bF}{F_{\bar\eta}}
\newcommand{\dx}{\mathrm d}
\DeclareMathOperator{\Alb}{Alb}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\length}{length}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\mult}{mult}
\DeclareMathOperator{\divisor}{div}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\gf}{F_\eta}
\newcommand{\td}{\widetilde d}
\newcommand{\tm}{\widetilde\mu}

\title[The sharp Miyaoka--Yau type inequality in positive characteristic]{The sharp Miyaoka--Yau type inequality\\
in positive characteristic}
\author[Yi Gu]{Yi Gu}
\address{School of Mathematical Sciences, Soochow University, Suzhou, 215006, P. R. of China}
\email{sudaguyi2017@suda.edu.cn}
\begin{document}

\begin{abstract}
Let $S$ be a smooth projective surface of general type over an
algebraically closed field of characteristic $p>0$. We determine
the optimal constant $K_p$ in the Miyaoka-Yau type inequality $K_S^2\le K_p\ch$ for every $p$.
\end{abstract}
\maketitle

\section{Introduction}\label{s:intro}

The Miyaoka--Yau inequality \cite{Miy,Yau} for a smooth minimal
complex projective surface $S$ of general type is
\[
                          K_S^2\le 3c_2(S).
\]
By Noether's formula
\begin{equation}\label{noether}
                       K_S^2+c_2(S)=12\ch ,
\end{equation}
this is equivalent to $K_S^2\le9\ch$. In positive characteristic
even the weaker bound $K_S^2\le12\ch$ can fail. Indeed, Raynaud's
construction gives surfaces of general type with $c_2(S)<0$ in
every characteristic $p\ge5$ \cite{Ray}.

Let $k$ be an algebraically closed field of characteristic $p>0$.
For smooth projective surfaces of general type over $k$, Gu, Sun
and Zhou proved the uniform bound $K_S^2\le32\ch$ and showed that
$K_S^2>18\ch$ forces the Albanese fibration of the minimal model
to have genus two. Their example in characteristic two attains
the bound \cite[Theorem 1.5, Corollary 3.4 and \S4.3.3]{GSZ}.
In particular $\ch>0$, since the minimal model has positive
canonical square. We ask how the optimal bound depends on $p$.
Put
\[
                 K_p=\sup_S\frac{K_S^2}{\ch}.
\]
Blowing up a point preserves $\ch$ and decreases $K_S^2$ by one,
so the supremum can be taken over minimal surfaces.

\begin{thm}\label{main}
Every smooth projective surface $S$ of general type in characteristic
$p>0$ satisfies $K_S^2\le K_p\chi(\OO_S)$. Equality is attained for
every $p$, and the optimal constants are
\begin{equation}\label{formula}
 K_p=
 \begin{cases}
 32 & p=2,\\
 22 & p=3,\\[2pt]
 \displaystyle\frac{4(3p+1)(p-3)}{p^2-4p-1} & p\ge5 .
 \end{cases}
\end{equation}
\end{thm}

For $p\ge5$, \eqref{formula} confirms Gu's conjecture for the
reciprocal invariant $\kappa_p=1/K_p$
\cite[Question 1.2, Theorem 1.3, Conjecture 1.4 and Corollary 5.8]{Gu}.
The results there include $\lim_{p\to\infty}\kappa_p=1/12$,
$\kappa_5=1/32$ and the conjectured bound when the
generic fibre of the Albanese fibration has genus $(p-1)/2$ and
is a flat double cover of a smooth conic.
For $c_2(S)<0$ the conjecture was subsequently proved for every
hyperelliptic Albanese fibration, with equality precisely for
Raynaud's surfaces \cite[Corollary 3.5]{GSZ}.
The remaining questions concern non-hyperelliptic fibrations
for $p\ge7$ and the optimal bound in characteristic three.

\subsection{The slope problem}

All the constants in \eqref{formula} exceed $12$. By \eqref{noether}
it suffices to treat minimal surfaces with $c_2(S)<0$.
Shepherd-Barron's theorem \cite{SB} gives an Albanese fibration
$f\colon S\to C$ whose geometric generic fibre is an integral
singular rational curve. Write $b=g(C)$, let $g$ be the arithmetic
genus of the fibres, and put $\chi_f=\deg f_*\omega_{S/C}$.
A lower bound for $K_{S/C}^2$ in terms of $\chi_f$ and $b-1$
can then give an upper bound for $K_S^2/\ch$.

For a relatively minimal fibration of genus $g\ge2$ in characteristic
zero, Xiao \cite{Xiao} proved
\begin{equation}\label{xiaogoal}
                  K_{S/C}^2\ge\frac{4g-4}{g}\chi_f .
\end{equation}
Sun, Sun and Zhou \cite{SSZ} introduced strong semistability into
this argument in positive characteristic. Inequality
\eqref{xiaogoal} holds if the generic fibre is smooth or
hyperelliptic, or if $b\le1$. It can fail for a singular
non-hyperelliptic geometric generic fibre
\cite[Theorem 2.7 and \S4.2]{GSZ}. In such examples $\chi_f$ can
be negative, so the direction of the inequality matters.

\begin{thm}\label{slope}
Let $f\colon S\to C$ be a relatively minimal surface fibration over
$k$, with geometrically integral generic fibre of arithmetic genus
$g\ge2$. If $2g=p-1$, then
\[
              K_{S/C}^2\ge\frac{4g-4}{g}\chi_f .
\]
\end{thm}

The key point is to estimate the degree of the moving part of
a canonical subsystem after pullback to the normalization.
For a singular curve this degree may be smaller than the degree
of the torsion-free image of evaluation. When $2g=p-1$ and the
generic fibre is not smooth, the geometric generic fibre has a
single cusp with value semigroup $\langle2,p\rangle$. Canonical
sections have even orders at this cusp. It follows that every
subspace of dimension $r$ has moving degree at least $2(r-1)$,
which is exactly the estimate needed in Xiao's argument.
For rational geometric generic fibres of genus $p-1$ we bound
the fixed degree instead. This gives the estimate
$\Phi\le12\Psi-6v_n$ in \eqref{newphi}.

\subsection{Equality and numerical invariants}

For a minimal surface with $c_2(S)<0$ we use the Albanese fibration
and the notation above. In the genus-two case in characteristic
three, a \emph{ruled model} is a projective line bundle over $C$
whose generic fibre is identified with the target of the canonical
double cover. Denote by $M$ the reduced branch divisor of the
normalized cover on this model.

\begin{thm}\label{equality}
Let $S$ be a smooth minimal projective surface of general type.
Equality $K_S^2=K_p\chi(\OO_S)$ implies $c_2(S)<0$. Under this
last hypothesis the following are necessary and sufficient conditions
for equality.
\begin{enumerate}
\item For $p=2$, one has $g=2$ and all closed fibres are integral.
\item For $p=3$, one has $g=2$ and on a ruled model minimizing
$M^2$ one has $M^2=0$. At every singular point of
$M$ the completed equation is $z^3=t^{6j+1}$ for an integer
$j\ge1$, where $t$ is a uniformizer of the completed base. This
condition is independent of the minimizing model.
\item For $p\ge5$, one has $2g=p-1$ and all closed fibres are integral.
\end{enumerate}
\end{thm}

For $p\ge5$ we prove the sufficiency of the integrality condition
by studying the foliation on the ruled surface obtained after
purely inseparable base change.

\begin{thm}\label{numbers}
In Theorem~\ref{equality} the possible triples
$(b-1,K_S^2,\chi(\OO_S))$ are exactly
\begin{equation}\label{triples}
\begin{cases}
 a(5,32,1)&p=2,\\
 a(3,22,1)&p=3,\\
 \displaystyle a\left(p,(p-3)(3p+1),\frac{p^2-4p-1}{4}\right)
     &p\ge5,
\end{cases}
\qquad a\in\mathbb Z_{>0}.
\end{equation}
For $p\ge7$ every such triple occurs with non-hyperelliptic
geometric generic fibre.
\end{thm}

Sections~\ref{s:method} and \ref{s:slope} establish the slope
estimate. Section~\ref{s:reduction} gives the numerical bounds
for $p\ge5$ and $p=2$. Section~\ref{s:three} treats characteristic
three, including the least positive value of $22\ch-K_S^2$ on
minimal surfaces. We prove the remaining equality criteria in
\S\ref{s:integral} and construct examples in
\S\S\ref{s:examples}--\ref{s:nonhyp}.

\section{Xiao's method in positive characteristic}\label{s:method}

We recall the Frobenius version of Xiao's method
\cite[Lemma 2]{Xiao}, \cite[\S2]{SSZ}. We follow the notation and
intersection argument of \cite[\S2.1, in particular (5)--(13)]{GSZ}.
The distinction between the two evaluation maps below will be
needed when the geometric generic fibre is singular.

\subsection{The relative invariants}

A surface fibration $f\colon S\to C$ is a surjective morphism from
a smooth projective surface onto a smooth projective curve with
$f_*\OO_S=\OO_C$. It is relatively minimal if no fibre contains a
$(-1)$-curve. We assume relative minimality and geometric integrality
of the generic fibre. Write $F$ for a general fibre and also for its
numerical class, $g=p_a(F)\ge2$ and $b=g(C)$. Put
\[
 K_{S/C}=K_S-f^*K_C,\qquad
 E=f_*\omega_{S/C},\qquad \chi_f=\deg E,\qquad
 l(f)=h^0\big(C,(R^1f_*\OO_S)_{\rm tor}\big).
\]
The relative invariants satisfy
\begin{align}
 K_{S/C}^2&=K_S^2-8(g-1)(b-1),\label{relative}\\
 \chi_f&=\ch-(g-1)(b-1)+l(f).\label{chiF}
\end{align}
Indeed $K_{S/C}\cdot F=2g-2$. The morphism $f$ is flat over the
regular curve $C$, and its fibres are Gorenstein. Relative duality
identifies $E$ with $(R^1f_*\OO_S)^\vee$. Riemann--Roch on $C$
applied to the torsion-free quotient of $R^1f_*\OO_S$, together
with Leray, gives \eqref{chiF}. Keeping the term $l(f)$ will be
useful when the fibres may have multiplicities.

Let $\eta$ be the generic point of $C$, let $K=k(C)$ and put
$\gf=S\times_C\operatorname{Spec}K$ and
$\bF=\gf\times_K\operatorname{Spec}\kk$.
The local rings of $\gf$ are local rings of $S$, so $\gf$ is
regular. It need not be smooth over $K$. The relative dualizing
sheaf restricts to the dualizing sheaf after either base change.
Hyperellipticity of an integral Gorenstein
curve over an algebraically closed field means the existence of a
finite flat morphism of degree two from the curve to $\PP^1$.
For a fibration we test this on $\bF$. This is equivalent to
the same condition on a general fibre. Indeed, over the open set
of integral fibres the graphs of degree two maps to $\PP^1$ form
a scheme of finite type over the base. They are an open locus of
the relative Hilbert scheme for a fixed Hilbert polynomial, since
the degree of the graph for a product polarization is fixed.
Its image is constructible, so it contains the generic point
exactly when it contains a dense open set.

\begin{lem}\label{generation}
The dualizing sheaf of $\bF$ is generated by its global sections.
\end{lem}
\begin{proof}
Suppose that $P$ is a base point. Denote its ideal by
$\mathcal I_P$. Duality and Riemann--Roch give
\[
                 \dim_{\kk}\Hom(\mathcal I_P,\OO_{\bF})=2.
\]
At a smooth point this gives a morphism of degree one to $\PP^1$,
contrary to $g\ge2$. At a singular point every homomorphism from
the maximal ideal to the local ring has image in the maximal ideal,
since a surjection would make the ideal principal. Hence
$\mathcal Hom(\mathcal I_P,\OO_{\bF})$ is the endomorphism algebra
of $\mathcal I_P$. Its relative spectrum is finite, integral and
birational over $\bF$, so its global functions are constant.
\end{proof}

\subsection{The filtration and the fixed divisors}

In formulas involving Frobenius, $k$ denotes the iteration index.
Let $F_C$ and $F_S$ be the absolute Frobenius morphisms.
By Langer's theorem \cite[Theorem 2.7]{Lan}, for $k\ge k_0$
the Harder--Narasimhan filtration
\begin{equation}\label{filtration}
             0=E_0\subset E_1\subset\cdots\subset E_n=F_C^{k*}E
\end{equation}
has strongly semistable quotients. This means that the quotients
remain semistable under all Frobenius pullbacks. Put
\[
 r_i=\rk E_i,\qquad \mu_i=\mu(E_i/E_{i-1}),\qquad
 \mu_{n+1}=0,\qquad \tm_i=\mu_i/p^k ,
\]
where $\mu$ denotes degree divided by rank. Since $r_n=g$, we have
\begin{equation}\label{degree}
             \chi_f=\sum_{i=1}^n r_i(\tm_i-\tm_{i+1}).
\end{equation}
Only the differences with $i<n$ are necessarily positive.

Form $S'=S\times_{C,F_C^k}C$ with projections
$\alpha\colon S'\to S$ and $f'\colon S'\to C$. Denote by
$F^k_{/C}\colon S\to S'$ the relative Frobenius, so that
$\alpha F^k_{/C}=F_S^k$. Consider the two images
\[
\begin{aligned}
 L'_i&=\operatorname{im}\big(f'^*E_i\longrightarrow
                   \alpha^*\omega_{S/C}\big),\\
 L_i&=\operatorname{im}\big(f^*E_i\longrightarrow
                   F_S^{k*}\omega_{S/C}\big).
\end{aligned}
\]
The first arrow is the restriction of the pullback of evaluation
by $\alpha$. Pulling this arrow back by $F^k_{/C}$ gives the second.
The associated rational maps are
$\phi'_i\colon S'\dashrightarrow\PP(E_i)$ and
$\phi_i=\phi'_i F^k_{/C}$. We use projective bundles of quotients.

On the smooth surface $S$ write
\[
 L_i=\mathcal I_{T_i}\,\omega_{S/C}^{\otimes p^k}(-Z_i),
 \qquad Z_1\ge Z_2\ge\cdots\ge Z_n\ge0 ,
\]
where $Z_i$ is the divisorial fixed part and $T_i$ is finite.
On $U_i=S\setminus T_i$ the map
$\phi_i$ is a morphism and $\phi_i^*\OO_{\PP(E_i)}(1)=L_i|_{U_i}$.
Set
\[
 N_i=c_1(L_i)-\mu_iF=p^kK_{S/C}-Z_i-\mu_iF,\qquad
 d_i=N_i\cdot F,\qquad d_{n+1}=p^k(2g-2),\qquad
 \td_i=d_i/p^k .
\]
By Lemma~\ref{generation}, $Z_n$ is vertical and $d_n=d_{n+1}$.

Each $N_i$ is nef. Indeed, on the normalization
of an integral curve in $S$ the image in the pullback of
$L_i^{\vee\vee}$ is a line bundle quotient of the pullback of $E_i$.
For a horizontal curve of degree $a$ this quotient has degree at
least $a\mu_i$ by the strong semistability of the graded pieces.
For a vertical curve it is globally generated. Both assertions
give the required nonnegative intersection.

\subsection{The reduction to a Clifford type inequality}

We apply the intersection argument to $N_1,\ldots,N_n$. Before
and after division by $p^{2k}$, it gives
\begin{align}
 p^{2k}K_{S/C}^2
 &\ge\sum_{i=1}^n(d_i+d_{i+1})(\mu_i-\mu_{i+1}),\label{raw}\\
 K_{S/C}^2
 &\ge\sum_{i=1}^n(\td_i+\td_{i+1})(\tm_i-\tm_{i+1}).
 \label{xiao}
\end{align}
To see this, for $i<j\le n$ intersect $N_j-N_i$ with $N_i+N_j$.
The term from $Z_i-Z_j$ is nonnegative, whence
\[
 N_j^2-N_i^2\ge(d_i+d_j)(\mu_i-\mu_j).
\]
Moreover $K_{S/C}$ is relatively nef by adjunction and relative
minimality. A component of square zero is numerically proportional
to $F$, and a component of negative square with negative canonical
degree would be a $(-1)$-curve. Consequently
\[
 (p^kK_{S/C})^2-N_n^2
 = (p^kK_{S/C}+N_n)\cdot Z_n+2d_n\mu_n\ge 2d_n\mu_n .
\]
Summing these formulas and using $N_1^2\ge0$ proves \eqref{raw}.
In particular the last term of \eqref{xiao} is exactly
$4(g-1)\tm_n$, even when $\tm_n<0$.

Suppose that
\begin{equation}\label{clifford}
       d_i\ge p^k(2r_i-2),\qquad\text{equivalently}\quad
       \td_i\ge 2(r_i-1)\quad(1\le i\le n).
\end{equation}
Since $r_{i+1}\ge r_i+1$ for $i<n$, applying \eqref{clifford}
to those terms of \eqref{xiao} gives
\begin{equation}\label{sum}
                K_{S/C}^2\ge4\chi_f-2(\tm_1+\tm_n).
\end{equation}
Keeping only the indices $1,n$ in the intersection argument gives
\begin{equation}\label{endpoints}
                K_{S/C}^2\ge(2g-2)(\tm_1+\tm_n),
\end{equation}
since $d_1\ge0$. For $n=1$ this follows from the last term alone.
Adding $(g-1)$ times \eqref{sum} to \eqref{endpoints} proves
\eqref{xiaogoal}.

There are two familiar cases in which \eqref{clifford} holds.
In the hyperelliptic case
a subsystem of dimension $r_i\ge2$ factors through the canonical
double cover onto a rational normal curve. The map defined by the
subsystem has degree at least two onto its nondegenerate image.
Consequently
\begin{equation}\label{hyper}
 d_i=p^k\deg(\phi'_i)\deg(\phi_i(F))\ge p^k\cdot2(r_i-1).
\end{equation}
Here the degrees of the rational maps are computed on the
general fibres, resolving the maps on the normalizations.
For $r_i=1$ the estimate follows from nefness.
If $L'_i$ is locally free along a general fibre
$F'$ of $f'$, then $\td_i=\deg(L'_i|_{F'})$ and Clifford's theorem
applies to this special line bundle \cite[Theorem 1.3]{Lie}.
The second argument applies in particular when $\gf$ is smooth.
If $b\le1$, one can take $k=0$ and use the regularity of $\gf$.
We now compute $\td_i$ without assuming local freeness of $L'_i$.

\section{Canonical systems on the normalization}\label{s:slope}

\subsection{The degree in the intersection formula}

Let $\nu\colon\widetilde F\to\bF$ be the normalization.
For a nonzero subspace $W\subset H^0(\bF,\omega_{\bF})$ of
dimension $r$, write
\[
 \mathcal L_W=\operatorname{im}(W\otimes\OO_{\bF}\to\omega_{\bF}),
 \qquad \mathcal L_W=\omega_{\bF}\mathcal J_W .
\]
Define the divisor $Z(W)$ on $\widetilde F$ by
$\mathcal J_W\OO_{\widetilde F}=\OO_{\widetilde F}(-Z(W))$. Put
\begin{equation}\label{movingdegree}
 d(W)=2g-2-\deg Z(W)=\deg(\nu^*\mathcal L_W/\mathrm{torsion}).
\end{equation}
Orders of sections are measured in a local frame of
$\nu^*\omega_{\bF}$ pulled back from $\bF$. This convention matters
at a cusp. The line bundle in \eqref{movingdegree} carries $r$
independent sections without common zeros, so $d(W)\ge r-1$.

\begin{lem}\label{comparison}
For the filtration \eqref{filtration} there is a flag of subspaces
$W_i\subset H^0(\bF,\omega_{\bF})$ such that
\[
                   \dim W_i=r_i,\qquad \td_i=d(W_i).
\]
\end{lem}
\begin{proof}
Choose a $K$-basis $s_1,\ldots,s_g$ of $E_\eta=H^0(\gf,\omega_{\gf})$.
In the basis $1\otimes s_j$ of the Frobenius pullback the evaluation
on $\bF$ is
\[
   (c_j)_j\longmapsto\sum_jc_js_j^{p^k}
                =\left(\sum_jc_j^{1/p^k}s_j\right)^{p^k}.
\]
Taking coordinatewise $p^k$-th roots of the vectors in
$(E_i)_{\bar\eta}$ gives $W_i$. This is a semilinear bijection
onto its image, preserving dimensions and inclusions.

The subscheme $T_i$ misses the generic fibre. Hence evaluation
surjects onto the restriction of $L_i^{\vee\vee}$ there, and still
does so after pullback to $\widetilde F$. Its inclusion into the
ambient line bundle remains injective on $\widetilde F$, since it is
nonzero at the generic point. The displayed formula gives
\[
 \nu^*(L_i^{\vee\vee}|_{\bF})
     \simeq(\nu^*\omega_{\bF})^{\otimes p^k}(-p^kZ(W_i)).
\]
The degree of an invertible sheaf is unchanged by normalization.
Taking degrees therefore gives $d_i=p^kd(W_i)$.
\end{proof}

The degree in Lemma~\ref{comparison} differs in general from the
degree of the image of evaluation on $\bF$. Recall that the degree
of a torsion-free sheaf
$\mathcal L$ of rank one on $\bF$ is
$\chi(\mathcal L)-\chi(\OO_{\bF})$. Thus
\[
 \deg\mathcal L_W-d(W)
      =\deg Z(W)-\length(\OO_{\bF}/\mathcal J_W)\ge0.
\]
Indeed, locally a general linear combination of generators of
$\mathcal J_W$ attains the minimum order on each of the finitely
many branches. Its principal ideal is contained in $\mathcal J_W$,
and its colength is the sum of those orders. For the latter equality apply multiplication by the generator
to the normalization exact sequence. On the finite length module
$\nu_*\OO_{\widetilde F}/\OO_{\bF}$ the kernel and cokernel of
multiplication have the same length. Equality holds for invertible
$\mathcal L_W$. In general, a lower bound on $\deg\mathcal L_W$
alone does not give the desired lower bound on $d(W)$.

\subsection{The first two possible genera}

For this subsection suppose that $\widetilde F=\PP^1_{\kk}$.
The first Frobenius step determines the possible completed local
rings in the two genera that occur below.

\begin{lem}\label{cusps}
Assume $p\ge5$ and write $m=(p-1)/2$.
\begin{enumerate}
\item If $g=m$, the only singularity of $\bF$ has completed local
ring $\kk[[u^2,u^p]]$. The non-smooth point of $\gf$ has degree $p$
over $K$.
\item If $g=2m$, the singularities of $\bF$ are either two cusps with
completed local ring $\kk[[u^2,u^p]]$ or one cusp with completed local
ring $\kk[[u^3,u^p]]$.
\end{enumerate}
In both cases the normalization of $(\gf)_{K^{1/p}}$ is a smooth conic.
\end{lem}
\begin{proof}
Since $g<(p^2-1)/2$, the normalization $G_1$ of $\gf^{(p)}$
is a smooth conic over $K$. This and the assertion on the degree
of the non-smooth point for $g=m$ follow from
\cite[Corollary 2.8]{Gu}. The field isomorphism $K^{1/p}\to K$
given by $p$-th power identifies $(\gf)_{K^{1/p}}$ with
$\gf^{(p)}$ over the corresponding fields.

The relative Frobenius gives a purely inseparable map $\gf\to G_1$ of
degree $p$. At a closed point the resulting finite extension of
discrete valuation rings $U\subset V$ has rank $p$. It is generated
by an element $z$ with $z^p\in U$. Indeed, for residue degree $p$
lift a residue generator. For ramification index $p$ take a uniformizer
of $V$. In either case the images of $1,z,\ldots,z^{p-1}$ form a
basis of $V/\mathfrak m_U V$ over the residue field of $U$.
Nakayama's lemma and normality of $U$ give the claim. The local
presentation $V=U[Z]/(Z^p-z^p)$ spreads to a neighbourhood of the
point of $G_1$.

After extending scalars to $\kk$ and completing, the equation becomes
$Z^p=h(x)$, where $x$ is a local parameter on the smooth curve
$(G_1)_{\kk}$. A translation of $Z$ by a power series removes all terms
of $h$ of degree divisible by $p$. Some term remains, since $\bF$ is
reduced and excellent. If $e$ is its least remaining exponent, we may
absorb the unit multiplying $x^e$ into $x$ by taking an $e$-th root.
The resulting local ring is $\kk[[u^e,u^p]]$. Its $\delta$-invariant
is the number of gaps of $\langle e,p\rangle$, namely
$(e-1)(p-1)/2$. This follows by taking the least element in each
residue class modulo $p$, which gives $0,e,\ldots,(p-1)e$ in some
order. As $\sum\delta=g$, the two alternatives follow.
\end{proof}

\begin{prop}\label{moving}
With the notation of Lemma~\ref{cusps}, every nonzero $W$ satisfies
\[
 \begin{array}{ll}
 d(W)\ge 2(r-1) &\text{if }g=m,\\[2pt]
 2g-2-d(W)\le 6(g-r)&\text{if }g=2m .
 \end{array}
\]
\end{prop}
\begin{proof}
Suppose first that $g=m$. Write $F=\bF$, let $Q$ be its cusp and
let $P$ be the point above $Q$ on the normalization. Put
\[
 A=\widehat{\OO}_{F,Q}=\kk[[t^2,t^p]],\qquad
 J=(t^p,t^{p+1},\ldots)=t^p\kk[[t]]\subset A .
\]
The restriction map
\[
 H^0(F,\omega_F)\longrightarrow
 \widehat{\omega}_{F,Q}\otimes_A A/J
\]
is injective. Indeed, the pullback of a section in its kernel
vanishes to order at least $p$ at $P$, whereas
$\deg\nu^*\omega_F=2g-2=p-3$.

Choose a local generator of $\omega_F$ at $Q$. In this frame the
target has basis $1,t^2,\ldots,t^{p-3},t^{p-1}$. Projection onto
the first $g$ coordinates is still injective on the image, by the
same degree argument. Thus the coefficients of $1,t^2,\ldots,t^{p-3}$
give an isomorphism $H^0(F,\omega_F)\simeq\kk^{\,g}$. In particular,
\[
 V_i=\{s\in H^0(F,\omega_F)\mid \ord_P(\nu^*s)\ge 2i\},
 \qquad \dim V_i=g-i\quad (0\le i\le g),
\]
since passage from $V_i$ to $V_{i+1}$ imposes just the vanishing
of the coefficient of $t^{2i}$.

Every nonzero canonical section thus has even order at $P$. Write
$Z(W)=2\ell P+Z'$ with $P\notin\operatorname{Supp}(Z')$. Since
$W\subseteq V_\ell$, we have $r\le g-\ell$. For $0\le j\le r-1$,
\[
 \dim(W\cap V_{\ell+j})\ge r-j,
\]
as $V_{\ell+j}$ has codimension $j$ in $V_\ell$. Take a nonzero
$s\in W\cap V_{\ell+r-1}$. Since $Z'$ is fixed away from $P$, we have
\[
 \divisor(\nu^*s)\ge 2(\ell+r-1)P+Z'=Z(W)+2(r-1)P .
\]
Taking degrees proves $d(W)\ge 2(r-1)$.

Now assume $g=2m$. Write $Z(W)=\sum a_P P$ and set
\[
 \mathcal I=\OO_{\bF}\cap\nu_*\OO_{\PP^1}(-Z(W))
              \subset\nu_*\OO_{\PP^1},\qquad
 q_0=\length(\OO_{\bF}/\mathcal I).
\]
At a cusp with local ring $\kk[[u^e,u^p]]$ the colength is the number
of semigroup elements strictly below $a_P$. Counting the multiples
of $e$ gives at least $a_P/e$. A smooth point contributes $a_P$.
Since $e\le3$, we have $\deg Z(W)\le3q_0$.

The sheaf $M=\omega_{\bF}\mathcal I$ is torsion-free of rank one
and has degree $2g-2-q_0$. By construction $W\subset H^0(M)$ and the
inclusion $M\hookrightarrow\omega_{\bF}$ is nonzero. The multiplication
pairing gives
\[
 h^0(M)+\dim\Hom(M,\omega_{\bF})-1\le g .
\]
Indeed, choose bases with distinct orders at a smooth point in both
spaces. The sums of the orders assume at least the indicated number of
values. The corresponding products are independent by their orders.
Serre duality and Riemann--Roch give $2h^0(M)\le\deg M+2$.
It follows that $q_0\le2(g-r)$, as required.
\end{proof}

\begin{rem}\label{optimal}
For $g=m$ the flag $V_{g-1}\subset\cdots\subset V_0$ attains the
bound in every dimension. Indeed, $\dim V_{g-r}=r$ and
$Z(V_{g-r})\ge 2(g-r)P$. Proposition~\ref{moving} gives the reverse
inequality on degrees, so $Z(V_{g-r})=2(g-r)P$. Thus
\[
 \min_{\dim W=r}d(W)=d(V_{g-r})=2(r-1)\qquad (1\le r\le g),
\]
even when $\bF$ is non-hyperelliptic.
\end{rem}

\begin{proof}[Proof of Theorem~\ref{slope}]
If $\gf$ is smooth, the line bundle argument at the end of
\S\ref{s:method} applies. Otherwise
the genus $g'$ of $\widetilde F$ is strictly less than $g$.
By Tate's genus change theorem \cite{Tate}, in the geometric form
of \cite[Corollary 2.3]{Sch}, $p-1$ divides $2(g-g')$. Since
$2g=p-1$, we have $g'=0$. Proposition~\ref{moving} applied to the
subspaces of Lemma~\ref{comparison} gives precisely
\eqref{clifford}. Now \eqref{sum} and \eqref{endpoints} give
\eqref{xiaogoal}.
\end{proof}

For a singular geometric generic fibre the estimate
\eqref{clifford} can fail even for a subspace in the filtration
\eqref{filtration}. We compute an example in \S\ref{ss:quartic}.

\section{The Albanese fibration and the upper bound}\label{s:reduction}

\subsection{From relative invariants to Chern numbers}

Let $S$ be minimal of general type with $c_2(S)<0$. We use the
reduction in \cite[Theorems 3.1--3.2 and Corollary 3.4]{GSZ}.
By Shepherd-Barron's theorem \cite{SB}, the Albanese morphism
induces a fibration $f\colon S\to C$ as in \S\ref{s:method}, with
$b\ge2$ and $g\ge2$. The geometric generic fibre is integral,
singular and rational. Tate's genus change theorem \cite{Tate,Sch}
therefore gives
\begin{equation}\label{tate}
                            p-1\mid 2g .
\end{equation}

\begin{lem}\label{betti}
For $c\in C(k)$ let $r_c$ be the number of irreducible components of
the reduced fibre. Then
\[
 b_1(S)=2b,\qquad
 b_2(S)-2=c_2(S)+4(b-1)\ge \sum_c(r_c-1),
\]
where $b_i$ are the $\ell$-adic Betti numbers for $\ell\ne p$.
\end{lem}
\begin{proof}
For the full fibre formula see \cite[(4.2)]{Gu}. Here we need only
the inequality, which follows from the intersection pairing.
The morphism to $C$ induces a surjection
$\Alb(S)\to\Jac(C)$. Factorization of the Albanese morphism
through $C$ gives a surjection in the other direction. This proves
the assertion about $b_1$. For each reducible fibre omit one
component. The intersection matrix of the remaining components is
negative definite by Zariski's lemma. Components in distinct fibres
are disjoint. Adjoining $F$ and an ample divisor gives independent
numerical classes, as is seen by intersecting first with $F$, then
with the components and finally with the ample divisor. Their
cohomology classes are independent as well. It remains to use
$c_2(S)=2-2b_1(S)+b_2(S)$.
\end{proof}

By \eqref{chiF}, \eqref{noether} and Lemma~\ref{betti},
\begin{equation}\label{Elower}
 \chi_f\ge\frac{K_S^2-4(b-1)}{12}-(g-1)(b-1).
\end{equation}
When \eqref{xiaogoal} holds, substitution of \eqref{relative} and
\eqref{Elower} gives
\begin{equation}\label{cliffordbound}
 K_S^2\ge\frac{(12g+8)(g-1)}{2g+1}(b-1),\qquad
 K_S^2\le h(g)\ch,\qquad h(g)=\frac{(12g+8)(g-1)}{g^2-g-1}.
\end{equation}
Indeed, the second inequality follows from the first by
$12\ch\ge K_S^2-4(b-1)$. Equality in the second inequality
requires $c_2(S)=-4(b-1)$,
$l(f)=0$ and equality in \eqref{xiaogoal}.

\subsection{Eliminating the first slope}

For a bound that does not require \eqref{clifford}, we keep the
coefficient in the argument of \cite[Proposition 2.10 and
Lemma 2.11]{GSZ} as a parameter. Intersecting
\[
 p^k K_S\equiv N_1+Z_1+\big(\mu_1+2p^k(b-1)\big)F
\]
with $K_S$ and using the nefness of $K_S,N_1$ gives the first of
the following equivalent inequalities.
\begin{align}
 K_S^2&\ge4(g-1)(b-1)+(2g-2)\tm_1,\label{top}\\
 K_{S/C}^2&\ge (2g-2)\tm_1-4(g-1)(b-1).\label{toprel}
\end{align}
Put $v_i=\tm_1-\tm_i$, so that $0=v_1<\cdots<v_n$. Write
\begin{align*}
 \Phi&=\sum_{i=1}^{n-1}(\td_i+\td_{i+1})(v_i-v_{i+1})+4(g-1)v_n,\\
 \Psi&=\sum_{i=1}^n(r_i-r_{i-1})v_i
      =g v_n+\sum_{i=1}^{n-1}r_i(v_i-v_{i+1}),\qquad r_0=0.
\end{align*}
By \eqref{degree}, $\Psi=g\tm_1-\chi_f$. Writing both sums in
terms of successive differences gives
\begin{equation}\label{differences}
\begin{aligned}
 \Phi&=\sum_{i<n}\big(4(g-1)-\td_i-\td_{i+1}\big)(v_{i+1}-v_i),\\
 \Psi&=\sum_{i<n}(g-r_i)(v_{i+1}-v_i).
\end{aligned}
\end{equation}

\begin{lem}\label{numerical}
If $c\ge4(g-1)/g$ and $\Phi\le c\Psi$, then
\begin{equation}\label{lossbound}
 \frac{K_S^2}{b-1}\ge
           \frac{4c(g-1)(3g+2)}{c(5g+1)-12(g-1)} .
\end{equation}
\end{lem}
\begin{proof}
By \eqref{xiao} and \eqref{degree},
\[
 K_{S/C}^2\ge4(g-1)\tm_1-\Phi
       \ge\big(4(g-1)-cg\big)\tm_1+c\chi_f .
\]
Since the coefficient of $\tm_1$ is nonpositive, use its upper
bound from \eqref{top}, or equivalently \eqref{toprel}. By
\eqref{relative} and \eqref{Elower} we get
\begin{align*}
 K_S^2-8(g-1)(b-1)
 &\ge \big(4(g-1)-cg\big)
             \left(\frac{K_S^2}{2g-2}-2(b-1)\right)\\
 &\quad+c\left(\frac{K_S^2-4(b-1)}{12}-(g-1)(b-1)\right).
\end{align*}
Collecting terms gives \eqref{lossbound}. Its denominator is positive
by the assumption on $c$.
\end{proof}

\begin{cor}\label{smallreduction}
If $g\ge3$, then $12(b-1)\le K_S^2\le18\ch$.
If $g=2$, then $K_S^2\ge32(b-1)/5$ and $K_S^2\le32\ch$.
\end{cor}
\begin{proof}
We recall the calculation since we shall need the lower bounds
in \S\ref{s:gap}.
For $g=2$ condition \eqref{clifford} is automatic, so we can use
\eqref{cliffordbound}. For $g=3$ the same formula applies in the
hyperelliptic case and gives $K_S^2\ge88(b-1)/7$. Otherwise
the inequality of Horikawa and Konno \cite{Hor,Kon} gives
$K_{S/C}^2\ge3\chi_f$. The validity of Konno's proof in arbitrary
characteristic is noted in \cite[Proposition 2.9]{GSZ}.
Now \eqref{Elower} gives $K_S^2\ge12(b-1)$.

For $g=4$ and $g\ge5$ we can take $c=5$ and $c=2g-4$, respectively.
To check $\Phi\le c\Psi$ in \eqref{differences}, fix $i<n$.
Put $t=g-r_i$. For $t=1$ we have
$\td_{i+1}=2g-2$ and $\td_i\ge g-2$, giving
$4(g-1)-\td_i-\td_{i+1}\le g$. For $t\ge2$, use
$\td_j\ge r_j-1$ to bound the same expression by $2g+2t-3$.
In both cases the bound is at most $ct$. For $g=4$ the right side of
\eqref{lossbound} is $280/23>12$. For $g\ge5$ the
numerator minus twelve times the denominator is
\[
           8\big((g-2)(3g^2-16g-5)+18(g-1)\big)>0,
\]
since $3g^2-16g-5\ge-10$ for $g\ge5$.
Finally $12\ch\ge K_S^2-4(b-1)$ gives the asserted upper bounds.
\end{proof}

\subsection{Removal of the hyperellipticity assumption}

\begin{prop}\label{large}
Let $p\ge5$ and set $L_p=(3p+1)(p-3)/p$. Then
$K_S^2\ge L_p(b-1)$, with strict inequality if $2g>p-1$.
\end{prop}
\begin{proof}
By \eqref{tate}, $g$ is a positive multiple of $m=(p-1)/2$.

If $g=m$, Theorem~\ref{slope} gives \eqref{xiaogoal}. Substitution
in \eqref{cliffordbound} gives $K_S^2\ge L_p(b-1)$.

If $g=2m=p-1$, Lemma~\ref{comparison} and
Proposition~\ref{moving} imply, for $i<n$,
\[
 4(g-1)-\td_i-\td_{i+1}
 \le 6(g-r_i)+6(g-r_{i+1})\le12(g-r_i)-6 .
\]
By \eqref{differences} this gives
\begin{equation}\label{newphi}
                     \Phi\le12\Psi-6v_n\le12\Psi .
\end{equation}
The coefficient $12$ works uniformly in $g$, although for small
$g$ the preceding corollary uses a smaller coefficient.
Applying \eqref{lossbound} with $c=12$ gives
\[
 \frac{K_S^2}{b-1}\ge\frac{(g-1)(6g+4)}{2g+1}
   =L_p+\frac{(g+2)(5g+2)}{(g+1)(2g+1)}>L_p .
\]

If $g\ge3m$, then $\tm_1\ge\chi_f/g>-(b-1)$ by \eqref{Elower}
and $K_S^2>0$. Hence \eqref{top} gives
\[
 K_S^2>(2g-2)(b-1)\ge(3p-5)(b-1)>L_p(b-1).
\]
\end{proof}

Since $L_p>4$, we have $12\ch\ge K_S^2-4(b-1)\ge(1-4/L_p)K_S^2$.
Substitution of the value of $L_p$ yields
\begin{equation}\label{boundlarge}
              \ch\ge\frac{p^2-4p-1}{4(3p+1)(p-3)}K_S^2 .
\end{equation}
This proves the upper bound in Theorem~\ref{main} for $p\ge5$.
For $p=2$ it follows from Corollary~\ref{smallreduction}.

\section{Characteristic three}\label{s:three}

Suppose $p=3$. We prove the bound $K_S^2\le22\ch$, characterize
equality and determine the smallest positive value of the difference
$22\ch-K_S^2$ for minimal surfaces. Write $B=b-1$.

For a minimal surface of general type, \eqref{noether} gives
$K_S^2\le12\ch$ if $c_2(S)\ge0$. If $c_2(S)<0$ and $g\ge3$,
Corollary~\ref{smallreduction} gives $K_S^2\le18\ch$. The latter
bound is sharp, even though the slope inequality \eqref{xiaogoal}
can fail. We first identify the source of the failure. The optimal
constant for surfaces will then be determined by fibrations of
genus two.

\subsection{A canonical pencil in genus three}\label{ss:quartic}

Consider the cyclic cover of degree four in
\cite[\S4.2 and Proposition 4.4]{GSZ}. We determine which term
of its Harder--Narasimhan filtration violates \eqref{clifford}.
In the notation of that construction,
$\pi\colon P=\PP(\EE)\to C$, $L=\det\EE$, $L^3\simeq\omega_C$
and $M^4\simeq\omega_C$. The branch divisor
$\Sigma=\Sigma_1+\Sigma_2$ is the disjoint union of a section and
a purely inseparable trisection with
\[
 \Sigma_1\in|\OO_P(1)|,\qquad
 \Sigma_2\in|\OO_P(3)\otimes\pi^*\omega_C^{-1}|.
\]
Set $\mathcal H=\OO_P(1)\otimes\pi^*M^{-1}$ and
$\delta=(2b-2)/12>0$. For the cyclic cover $\sigma\colon S\to P$
of degree four defined by $\Sigma$ and $\mathcal H$, let
$f=\pi\circ\sigma$. The cyclic cover formulas give
\[
 \sigma_*\OO_S=\bigoplus_{j=0}^3\mathcal H^{-j},\qquad
 \omega_{S/C}=\sigma^*(\omega_{P/C}\otimes\mathcal H^3).
\]
As $\omega_{P/C}=\OO_P(-2)\otimes\pi^*L$, we obtain
\[
 E=(\EE\otimes LM^{-3})\oplus LM^{-2}.
\]

The section defining $\Sigma_1$ gives a subbundle
$\OO_C\subset\EE$ with quotient $L$. The cubic defining $\Sigma_2$
is a pure cube on the geometric generic fibre. Hence the map
$\omega_C\to\Sym^3\EE$ factors through the subbundle
$F_C^*\EE$ of cubes. Its composite with the quotient to $L^3$
is nowhere zero by disjointness from $\Sigma_1$. This splits
$F_C^*\EE=\OO_C\oplus L^3$. It follows that the normalized slopes
in decreasing order are
\[
                    \tm_1=-\delta,\quad \tm_2=-2\delta,\quad
                    \tm_3=-5\delta .
\]
Indeed, $\deg L=4\delta$ and $\deg M=3\delta$.

On the geometric generic fibre take coordinates with
$\Sigma_1=(z=0)$ and $\Sigma_2=(x^3=0)$. The cyclic cover is the
plane quartic $w^4=x^3z$, embedded by its dualizing sheaf by
adjunction. The summand $L^3$ of $F_C^*\EE$
corresponds to $x^3$, the trivial summand to $z^3$, and the middle
slope comes from the cyclic coordinate $w$. The roots in
Lemma~\ref{comparison} therefore give the ordered basis $x,w,z$.
On the normalization,
\[
 [u:v]\longmapsto [x:w:z]=[u^4:u^3v:v^4],\qquad
 W_2=\langle u^4,u^3v\rangle .
\]
Thus $\td_2=4-3=1<2(r_2-1)$. In the local ring
$\kk[[u^3,u^4]]$ at the cusp the ideal $(u^3,u^4)$ has colength
one, whereas its extension to $\kk[[u]]$ has colength three.
In particular $\deg\mathcal L_{W_2}=3$.

The tautological class on $P$ has square $\deg L=4\delta$, so
\[
 K_{S/C}^2=4\big(4\delta+2\deg(LM^{-3})\big)=-24\delta,
 \qquad \chi_f=-8\delta .
\]
Thus $K_{S/C}^2<\frac83\chi_f$. The two branch components are
disjoint, and the second cuts out a triple point on each ruling.
Hence every closed fibre has the same quartic equation in suitable
coordinates. In particular all fibres are integral and $l(f)=0$.
Since $B=6\delta$, formulas \eqref{relative} and
\eqref{chiF} give $K_S^2=72\delta$ and $\ch=4\delta$, hence
$K_S^2=18\ch$.

The cusp above has semigroup $\langle3,4\rangle$. For genus three
in Theorem~\ref{slope} the characteristic is seven and the
semigroup in the singular case is $\langle2,7\rangle$, which
excludes this difference of one between canonical orders.
In characteristic three the hypothesis $2g=p-1$ would give
$g=1$. For non-hyperelliptic fibrations of genus three or four,
the proof of Corollary~\ref{smallreduction} does not use
\eqref{xiaogoal}.

\subsection{Ruled models in genus two}\label{ss:ruled}

From here through \S\ref{ss:equal3}, let $S$ be a minimal surface
of general type with $c_2(S)<0$ and let $f\colon S\to C$ be its
Albanese fibration of genus two. We now use $M$ for the branch
divisor of a double cover and $\Sigma$ for the tautological class
of a ruled surface.

The argument excluding $K_S^2=32\ch$ in
\cite[\S4.3.4]{GSZ} starts with the canonical double cover of
$\PP(E)$. Under that equality all fibres would be integral.
The branch would be smooth and, after a possible \'etale double
base change, would consist of two disjoint inseparable trisections.
Adjunction and disjointness would then give $b=1$, contradicting
$b\ge2$. To allow reducible fibres we start with the canonical map
on the generic fibre and vary the ruled model of the target.

The canonical system of $\gf$ is a pencil of degree two without base
points, by Lemma~\ref{generation} and faithful flatness.
It defines a finite separable map $\gf\to\PP^1_K$. Choose a
$\PP^1$-bundle $\varphi\colon P=\PP_C(\EE)\to C$ with
$\varphi_*\OO_P(1)=\EE$ and generic fibre
identified with that line. We call such a choice a ruled model.
Let $\pi_0\colon S_0\to P$ be the normalization of $P$ in $k(S)$.
It is finite. Its source is a normal surface, hence Cohen--Macaulay.
Its target is regular, so $\pi_0$ is flat by miracle flatness.
The generic line has inverse image $\gf$ by normality of $\gf$.

The trace splitting gives
\[
 (\pi_0)_*\OO_{S_0}=\OO_P\oplus\OO_P(-L),\qquad M\in|2L|,
\]
where the section defining $M$ is the product on the trace-zero
summand. In a local frame the equation is $w^2=h$ with $M=(h=0)$.
Normality forces $M$ to be reduced, since a square factor along a
prime divisor would allow a further integral element in codimension
one. Conversely a reduced branch gives a normal cover by Serre's
criterion. As $\chi(\OO_{\gf})=-1$, restriction to the generic line gives
$-1=2-\deg L_K$. Thus $M$ has relative degree six.

Write $M=H+V$ with $H$ horizontal and $V$ a sum of $v$ distinct
fibres. Denote a ruling by $F_P$ and write
\[
 \Sigma=c_1(\OO_P(1)),\qquad e=\deg\EE=\Sigma^2,\qquad
 M\equiv6\Sigma+d F_P,\qquad q=\frac{M^2}{12}=3e+d.
\]
The integer $q$ depends on the ruled model.

\begin{lem}\label{minimum}
One has $q\ge v$ on every ruled model. A model for which $q$ is
minimal has branch multiplicity at most three at every closed point.
\end{lem}
\begin{proof}
Each closed point of the reduced branch on $\PP^1_K$ splits over
$\kk$ into points whose multiplicities are powers of three, hence odd.
Indeed, the multiplicity is the inseparable degree of the residue
field. Normalizing the geometric double cover removes the even part
of each multiplicity. The remaining double cover of $\PP^1_{\kk}$
has genus zero, so the tame Hurwitz formula gives precisely two
distinct branch points. Their multiplicities in the original sextic
must both be three, since they sum to six. In homogeneous coordinates
the sextic consequently has the form
\begin{equation}\label{binary}
       aU^6+b_0U^3V_0^3+cV_0^6,\qquad b_0^2-4ac\ne0.
\end{equation}
The assertion on the coefficients descends to $K$ since the vanishing
of the other coefficients can be tested after extension of the field.

Write $\OO_P(H)=\OO_P(6)\otimes\varphi^*\LL$, with $\deg\LL=d-v$.
In a frame of $\EE$ the equation of $H$ has the same three terms as
\eqref{binary}, since its other coefficients vanish generically.
The map $F_C^*\EE\to\Sym^3\EE$ taking $1\otimes u$ to $u^3$ identifies
the span of the two cubes with the Frobenius pullback. Thus the equation
is a section of $\Sym^2(F_C^*\EE)\otimes\LL$ inside
$\Sym^6\EE\otimes\LL$. The determinant of the symmetric matrix of this
quadratic, multiplied by $-4$, is a nonzero section of
\[
      (\det\EE)^{\otimes 6}\otimes\LL^{\otimes2}.
\]
Its degree is $6e+2(d-v)=2(q-v)$, proving the lower bound.

Choose a model minimizing $q$. At a closed point of multiplicity
$a_0$, put $l=\lfloor a_0/2\rfloor$. Blow up the point by
$\epsilon\colon\widetilde P\to P$, with exceptional curve $E'$, then
contract the strict transform $F'$ of the old ruling. This elementary
transformation gives another ruled model with the same generic line.
On $\widetilde P$ the normalized branch is
$\widetilde M=\epsilon^*M-2lE'$, as is seen by dividing $w$ by the
$l$-th power of a local equation of $E'$. The branch on the new ruled
model is the pushforward of $\widetilde M$. Indeed the parity of the
valuation of the defining rational function is unchanged at every
surviving prime divisor. This also applies if the old ruling lies in
the branch. Since $(F')^2=-1$ and $\widetilde M\cdot F'=6-2l$,
the change of $q$ is
\[
       \frac{-4l^2+(6-2l)^2}{12}=3-2l .
\]
This would be negative if $a_0\ge4$.
\end{proof}

\subsection{The canonical resolution}\label{ss:resolution}

Fix a minimizing model. Starting with $M$, blow up a singular point of
the current branch and normalize the cover. At each step the branch
and half-branch are replaced by
\begin{equation}\label{blow}
 M_{\rm new}=\epsilon^*M_{\rm old}-2lE',\qquad
 L_{\rm new}=\epsilon^*L_{\rm old}-lE',\qquad
 l=\lfloor a_0/2\rfloor,
\end{equation}
where $a_0$ is the current multiplicity. The new exceptional curve is
in the branch exactly when $a_0$ is odd. The process terminates with
a smooth branch by the canonical resolution of a double cover in
odd characteristic
\cite[Definition 2.15 and (2.7)--(2.8)]{Gu}. Denote the final
base by $Y$, its branch by $M_Y$, and the smooth double cover by
$\pi\colon Z\to Y$. All the centres lie in closed fibres.

\begin{lem}\label{pairs}
Every centre has multiplicity $2$, $3$ or $4$. A centre of multiplicity
four is the immediate successor, locally, of a centre of multiplicity
three. The resulting pairs have disjoint sets of centres. The final
strict transforms of their first exceptional curves are exactly the
vertical $(-2)$-curves contained in $M_Y$.
\end{lem}
\begin{proof}
After blowing up a point of multiplicity $a_0$, let $U_0$ denote the
strict transform of the entire current branch, including all its old
exceptional components. Then $U_0\cdot E'=a_0$. At any point of $E'$
the multiplicity of $U_0$ is at most its local intersection with $E'$.

If $a_0=2$, the next multiplicity on $E'$ is at most two.
If $a_0=3$, the branch is $U_0+E'$ and the next multiplicity is at
most four. If it is four at $z$, then $\mult_z U_0=3$. All three
intersections with $E'$ are concentrated at $z$. Blowing up $z$,
the strict transforms of $U_0$ and $E'$ become disjoint, since their
intersection decreases by three. The new exceptional curve lies
outside the branch. It meets the transform of $U_0$ with total
intersection three and the transform of $E'$ transversely at a
separate point. The next multiplicity on it is therefore at most
three. This proves the multiplicity assertions by induction, using
Lemma~\ref{minimum} at the first step. The first exceptional curve
of each pair now has square $-2$ and is disjoint from the rest of
the branch. There will be no further centre on it.

Conversely let $D_0$ be a vertical branch component. At any blowup on
it the residual intersection $(M_{\rm old}-D_0)\cdot D_0$ decreases by
$2l-1$, by \eqref{blow} and smoothness of $D_0$. A component created
at a blowup starts with square $-1$ and residual intersection three.
To end with square $-2$ precisely one more blowup is allowed on it,
and this must remove all three intersections. Its centre must have
multiplicity four. An original vertical branch fibre starts with
square zero and residual intersection six. Its first decrease is one
and its second at most three. It cannot become disjoint from the
remaining branch after just two blowups.
\end{proof}

In the resolution let $m_j$ count the centres of multiplicity $j$
and put $n=m_4$. Within this section $n$ now denotes this count.
For the $n$ branch curves $A_i$ of square $-2$ the reduced inverse
images $J_i$ are disjoint smooth rational curves. As $\pi^*A_i=2J_i$
and $\deg\pi=2$, they have square $-1$. Contract them by
$\beta\colon Z\to S_{\min}$. The map to $C$ descends to $S_{\min}$ since the
contracted curves are vertical. Put
\[
                M^\circ=M_Y-\sum_i A_i,\qquad
                D=K_Y+\tfrac12 M^\circ.
\]
By adjunction for the cover and the blowup formula,
\begin{equation}\label{minimal}
       \beta^*K_{S_{\min}}\equiv K_Z-\sum_i J_i\equiv\pi^*D.
\end{equation}

\begin{lem}\label{contraction}
The divisor $D$ is relatively nef over $C$. In particular the
contractions of the $J_i$ give the minimal smooth surface $S$.
\end{lem}
\begin{proof}
Let $D_0$ be a vertical component on $Y$ with $D_0^2=-j$.
All such components are smooth rational curves, and the supports
of the fibres have simple normal crossings by construction.
The components of $M_Y$ are pairwise disjoint.
For $D_0=A_i$, adjunction gives $D\cdot D_0=0$.
For $D_0$ in $M^\circ$, its square is even because $M_Y$ is divisible
by two and $M_Y\cdot D_0=D_0^2$. It is negative since a branch fibre
has to be separated from the horizontal branch. Lemma~\ref{pairs}
gives $j\ge4$, so $D\cdot D_0=j/2-2\ge0$.

For $D_0$ outside $M_Y$ we have
\[
 D\cdot D_0=j-2+\tfrac12 M^\circ\cdot D_0 .
\]
This is nonnegative for $j\ge2$. For $j=0$ the ruling has not been
modified and $M^\circ\cdot D_0=6$. Suppose $j=1$. We show
$M^\circ\cdot D_0\ge2$ in each possible case.
\begin{enumerate}
\item If $D_0$ was created at a centre of multiplicity two, then
$M_Y\cdot D_0=2$. No later blowup took place on $D_0$, so it cannot
meet any $A_i$ created later. Its own centre could not lie on an
earlier $A_i$, since the only subsequent blowup on the first
exceptional of a pair is at the centre of multiplicity four.
\item If $D_0$ was created at a centre of multiplicity four, then
$M_Y\cdot D_0=4$. It met at most two older vertical components at
its creation, each transversely, and has undergone no further blowup.
Removing the $A_i$ therefore costs at most two intersections.
\item If $D_0$ is the strict transform of an original ruling, there
was exactly one blowup on it. Its centre had multiplicity two or
three, so $M_Y\cdot D_0=6-2=4$. Only one other vertical component
meets it.
\end{enumerate}
This proves relative nefness. By \eqref{minimal} and the projection
formula $K_{S_{\min}}$ is relatively nef, including on components lying
over split inverse images. Any rational curve on $S_{\min}$ is vertical
because $b\ge2$, by L\"uroth's theorem. Thus $S_{\min}$ is minimal.
Uniqueness of the minimal model of a surface of general type identifies
$S_{\min}$ with $S$ over $C$.
\end{proof}

\subsection{The bound and its defect}\label{ss:defect}

Put $\Delta=22\ch-K_S^2$. The branch self-intersection and the
number of exceptional curves account for the two terms in the
following formula.

\begin{prop}\label{p3}
For a genus-two Albanese fibration as in \S\ref{ss:ruled}, let
$q=M^2/12$ on a minimizing model and let $n$ count the centres
of multiplicity four in the canonical resolution. Then
\begin{equation}\label{surface3}
     \Ksq=8B+2q-n,\qquad \ch=B+q-n .
\end{equation}
Moreover
\begin{equation}\label{defect}
      \Delta=22\ch-\Ksq=\frac52 q+\frac74\big(b_2(S)-2-n\big)\ge0 .
\end{equation}
\end{prop}
\begin{proof}
Since $K_P\equiv-2\Sigma+(2B+e)F_P$, the double-cover formulas give
\[
 K_{S_0}^2=2(K_P+L)^2=8B+2q,\qquad
 \chi(\OO_{S_0})=2\chi(\OO_P)+\tfrac12 L\cdot(K_P+L)=B+q.
\]
These formulas apply to the initial normal cover. It is a local
hypersurface with dualizing sheaf $\pi_0^*\OO_P(K_P+L)$, and the
Euler characteristic follows from the trace splitting. Substituting
\eqref{blow} into the same formulas changes the two invariants by
$-2(l-1)^2$ and $-l(l-1)/2$, respectively. Only the $n$ centres of
multiplicity four contribute. Lemma~\ref{contraction} then adds $n$
to the canonical square and leaves the Euler characteristic unchanged.
This proves \eqref{surface3}.

Since $\pi$ is finite of degree two between smooth projective surfaces,
the map $\pi^*$ on $H^2_{\rm \acute et}(-,\mathbb Q_\ell)$ is injective
by $\pi_*\pi^*=2$. A ruled surface has second Betti number two,
and each point blowup increases it by one. Hence
\[
 b_2(S)=b_2(Z)-n\ge b_2(Y)-n=2+m_2+m_3\ge2+n,
\]
the last step following from Lemma~\ref{pairs}. Equivalently, one may
count components on each fibre. Each component on $Y$ has at least
one component over it on $Z$, and the contractions remove just $n$
components in total. Lemma~\ref{betti} gives the same estimate.

Finally, $b_2(S)-2=c_2(S)+4B$ by Lemma~\ref{betti} and the Euler
formula. Substitution of \eqref{noether} and \eqref{surface3} gives
\eqref{defect}. Both terms are nonnegative by Lemma~\ref{minimum}
and the preceding estimate.
\end{proof}

Together with the reduction at the beginning of this section,
Proposition~\ref{p3} proves $K_S^2\le22\ch$. Equality forces
$c_2(S)<0$ and $g=2$. It remains to determine when the two
terms in \eqref{defect} vanish.

\subsection{The equality criterion}\label{ss:equal3}

\begin{prop}\label{equal3}
Under the hypotheses of Proposition~\ref{p3},
$\Ksq=22\ch$ if and only if $q=0$
and all the singularities of $M$ have completed equation
$z^3=t^{6j+1}$ with $j\ge1$ and $t$ a uniformizer of the completed base.
In this case $n=2B/3$ and $B=3\ch$.
\end{prop}
\begin{proof}
Equality in \eqref{defect} implies $q=0$, $m_2=0$ and $m_3=n$.
Thus every centre belongs to a pair of Lemma~\ref{pairs}.

Suppose $q=0$. Then $v=0$, and the discriminant of \eqref{binary}
is nowhere zero. Indeed, its line bundle has degree zero and its
section is nonzero. In the ruled surface $\PP_C(F_C^*\EE)$ the
quadratic in the two cubes defines a finite \'etale double cover
$D_0\to C$, possibly disconnected. The branch $M=H$ is its inverse
image by the relative Frobenius of $P/C$. After a possible \'etale double
base change the branch thus consists of two disjoint, possibly
singular trisections. Over the completed local ring at any point
of $C$ the two sheets separate. Each branch germ,
in an affine fibre coordinate, has equation $z^3=a(t)$. Translating
$z$ removes the cube terms of $a(t)$. Not all terms can disappear
since a reduced curve of finite type over $k$ is analytically
reduced. The first remaining exponent
$e_0$ is prime to three, so a change of the base uniformizer gives
$z^3=t^{e_0}$.

For $e_0\ge7$, the first blowup has multiplicity three and gives
the branch $t(z_1^3-t^{e_0-3})=0$ in the chart $z=tz_1$.
The next multiplicity is four. In the chart $z_1=tz_2$ the branch
is $z_2^3=t^{e_0-6}$. The first exceptional curve is separated from
it, and the second is outside the branch. These are all the centres
in these two steps, since the strict transform of the original germ
has a single tangent direction at each step, distinct from that of
the first exceptional at the second step. For $e_0=1$ the branch
is smooth. For $e_0=2$ the first centre has multiplicity two. For
$e_0=4,5$ the centre of multiplicity three is followed by one of
multiplicity two or three, respectively. It cannot start a pair.
This proves the necessity of the stated local types.

Conversely, assume the stated types and $q=0$. The above computation
gives exactly $j$ pairs at a singularity of exponent $6j+1$.
To determine their total number, let $\widetilde H$ be the normalization
of $H$. On each component the induced map $\widetilde H\to D_0$
is purely inseparable of degree three. Indeed the generic pullback
by the relative Frobenius has degree three and is reduced. Such a
map between smooth curves over $k$ identifies its target with the
Frobenius twist of its source, since the field of cubes has index
three. Thus, summing over components $\widetilde H_i$,
\[
 \sum_i\big(2g(\widetilde H_i)-2\big)=2(2b-2)=4B .
\]
On the ruled surface $(K_P+H)\cdot H=12B$, since $q=v=0$.
Adjunction and the normalization exact sequence now give
$2\sum_P\delta_P(H)=12B-4B=8B$.
The semigroup $\langle 3,6j+1\rangle$ has $6j$ gaps.
It follows that $6n=4B$. Formula~\eqref{surface3} proves
$\ch=B/3$ and $\Ksq=22\ch$. Since the necessity argument
applies to every minimizing model, the criterion is independent of
the choice of such a model.
\end{proof}

\begin{rem}\label{residue3}
For $q=0$ the defect can also be read off from the individual
singularities of $M$. At such a point $P$ write the above exponent
as $e_P=6j_P+r_P$ with $r_P\in\{1,2,4,5\}$. Then
\begin{equation}\label{locdef}
      n=\sum_P j_P,\qquad
      22\ch-\Ksq=\frac72\sum_P(r_P-1).
\end{equation}
Indeed, once the exponent has been reduced to $r_P$, there are no
further centres of multiplicity four. This is immediate for $1,2,4$
from the proof and Lemma~\ref{pairs}. For exponent five the first
blowup gives $t(z_1^3-t^2)=0$. Substitution $t=z_1 v$ and removal
of the even exceptional part give $z_1 v(z_1-v^2)=0$. Now put
$z_1=vw$ to obtain $vw(w-v)=0$, with a transverse double point
in the other direction. The three distinct tangents at the triple
point leave only ordinary double points after one more blowup.
This proves the formula for $n$. The same normalization calculation
as above yields $\sum_P(e_P-1)=4B$, since the semigroup
$\langle 3,e_P\rangle$ has $e_P-1$ gaps. Now use
$22\ch-\Ksq=14B-21n$ from \eqref{surface3}.
\end{rem}

\begin{rem}\label{chain}
There is a concrete description of the fibres in this equality case.
At $c\in C$ write the two exponents as $6j_1+1$ and $6j_2+1$,
allowing $j_i=0$. If $j_1=j_2=0$, the fibre is an integral rational
curve with two ordinary cusps. Otherwise its reduced components form
a chain of length $1+j_1+j_2$, with a rational cuspidal curve at each
end and smooth rational curves in the interior. All components have
multiplicity one.

Indeed each pair appends two components to the corresponding end of
the ruling, with the first in the branch and the second outside it.
In the charts $z=tz_1$ and $z_1=tz_2$ the preceding vertical
component meets the new one at infinity, whereas the horizontal
contact is at zero. Thus each blowup is at a smooth point of a
reduced fibre, and the fibre on $Y$ is a reduced chain.
The inverse image of each nonbranch component is the double
cover of a line branched at two distinct points, with each multiplicity
one at an adjacent branch component and three at a remaining horizontal
contact. These covers are integral. Each simple contact is smooth and
each triple contact gives an ordinary cusp. The ramification curve
over a vertical branch component has multiplicity two in the fibre.
It meets its two neighbours transversely in distinct points, so its
contraction joins the neighbours in an ordinary node.
\end{rem}

\subsection{Surfaces attaining the bound}\label{ss:ex3}

By Proposition~\ref{equal3} the possible triples in the equality
case have the form $(b-1,K_S^2,\ch)=a(3,22,1)$. We construct a
surface for each positive integer $a$.

Let $C$ be the smooth projective model of
\[
                         y^3-y=x^{3a+2}.
\]
At any place above infinity with ramification index $e_0$ we have
$3\ord(y)=-(3a+2)e_0$. Thus $3$ divides $e_0$, so the cover has
degree three and a unique point $P_\infty$ above infinity. There
$\ord_\infty(x)=-3$ and $\ord_\infty(y)=-(3a+2)$. In particular
$t=y/x^{a+1}$ is a uniformizer. The equation gives
\[
 \alpha=x-t^{-3}=t^{-2}x^{-(2a+1)},\qquad
 \ord_\infty(\alpha)=6a+1.
\]
The map $x$ is \'etale off $P_\infty$ and $\dx x=\dx\alpha$ at
$P_\infty$, so $\divisor(\dx x)=6aP_\infty$ and $B=3a$.

Use the two open sets $C\setminus\{P_\infty\}$ and a neighbourhood
of $P_\infty$ on which $\alpha,t$ are regular and $t$ has no other
zero. Glue trivial projective lines over these open sets by
$u'=u-t^{-1}$. On the resulting ruled surface take the double
cover defined by the sextics
\begin{align*}
 w^2&=(u^3-x)(u^3-x-1),\\
 w^2&=(u'^3-\alpha)(u'^3-\alpha-1).
\end{align*}
Homogenize both right hand sides to degree six, taking $w$ of
weight three. The change $U'=U-t^{-1}V$, $V'=V$ identifies the
two sextics and has determinant one. Thus $M\in|\OO_P(6)|$,
$e=0$ and $q=0$. Its two cubic components $M_1,M_2$ are disjoint
and avoid the section at infinity. They are smooth
away from $P_\infty$ since $\dx x$ is nonzero there. They are
generically reduced since neither $x$ nor $x+1$ is a cube in $K$.
In particular the cover is integral and normal. Its generic fibre
is a regular curve of arithmetic genus two, as also follows from
the rank-two algebra on the generic line.

Over $P_\infty$ the two branch germs, at $u'=0,1$, have completed
equation $z^3=t^{6a+1}$ after changes of the local parameter.
The resolution of \S\ref{ss:equal3} gives $a$ pairs at each of these
points and no other centres. The proof of Lemma~\ref{contraction}
applies directly to the resolved cover, since it used only the branch
multiplicities and $b\ge2$ to prove minimality. Taking $n=2a$ in
the calculation of \eqref{surface3}, we get
\begin{equation}\label{example3}
            (\Ksq,\ch,c_2(S))=(22a,a,-10a).
\end{equation}
For the fibre class $F$ of $S\to C$ we have $K_S\cdot F=2$.
Thus $h^0(S,(1-j)K_S)=0$ for $j\ge2$, since $F$ is nef.
By Serre duality and Riemann--Roch,
\[
 h^0(S,jK_S)\ge \ch+\tfrac12 j(j-1)K_S^2 .
\]
Thus $S$ is of general type. The bound is attained, and the
equality criterion and the list of triples in
Theorems~\ref{equality} and \ref{numbers} follow in this
characteristic. In particular, $K_3=22$.

These examples are defined over $\mathbb F_3$. The two initial
centres are rational, and each later centre over either one is
the unique point of the corresponding branch germ requiring a
blowup. It is therefore rational. The disjoint ramification
curves contracted in Lemma~\ref{contraction} are projective lines
over $\mathbb F_3$ with normal bundle $\OO(-1)$, so the contractions
are defined over $\mathbb F_3$ as well.

\begin{ex}\label{qzero}
The condition $M^2=0$ alone does not give equality. Use the same
construction with $y^3-y=x^7$ and $t=x^2/y$. The pole orders of
$x,y$ at infinity are three and seven. Now
$\alpha=x-t^{-3}=-t^{-1}x^{-4}$ has order eleven, so $B=5$.
The two exponents are eleven and $n=2$ by Remark~\ref{residue3}.
The resolution and contractions give
$(\Ksq,\ch,c_2(S))=(38,3,-2)$ by \eqref{surface3}. The same
Riemann--Roch argument proves that the surface is of general type.
\end{ex}

\subsection{The least positive defect}\label{s:gap}

We return to an arbitrary smooth minimal projective surface of
general type in characteristic three and put $\Delta=22\ch-K_S^2$.

\begin{thm}\label{gap}
Let $p=3$ and let $S$ be a smooth minimal projective surface of
general type. Then either $K_S^2=22\chi(\OO_S)$ or
$K_S^2\le22\chi(\OO_S)-6$. The latter bound is attained with
$\chi(\OO_S)=1$.
\end{thm}

Minimality is necessary. Blowing up one point on a surface in
\eqref{example3} gives $\Delta=1$.

\begin{proof}[Proof of the inequality in Theorem~\ref{gap}]
If $c_2(S)\ge0$, then $\Delta\ge10\ch\ge10$ by Noether's
formula. Assume $c_2(S)<0$ and write $B=b-1$ as before.
If $g\ge3$, Corollary~\ref{smallreduction}
gives $12B\le \Ksq\le18\ch$. Thus $\Delta\ge4\ch$. If
$\Delta\le5$, then $\ch=1$ and $\Ksq\ge17$. Consequently
$4B\ge \Ksq-12\ch\ge5$, forcing $B\ge2$. This contradicts $12B\le18$.

Let $g=2$ and take a minimizing model as in
\S\ref{ss:ruled}. Set
$\xi=b_2(S)-2-n$. Call a vertical component on $Y$ split if
two distinct prime divisors of $Z$ dominate it under $\pi$.
If there are $s_0$ such components, the component count in the
proof of Proposition~\ref{p3} gives
\begin{equation}\label{countsplit}
       \xi\ge m_2+(m_3-n)+s_0 .
\end{equation}
Indeed each blowup adds a component downstairs, each split component
contributes one more upstairs, and the contractions remove exactly
$n$ components. Apply Lemma~\ref{betti} to the resulting fibres.

We claim that $\xi=0$ implies $q=0$. By \eqref{countsplit} all
centres occur in pairs and there is no split component.
Suppose an original ruling $F_P$ is contained in $M$. For each
centre of multiplicity three on its strict transform, the successor
of multiplicity four must also lie on this transform. In fact all
three intersections with the first exceptional curve concentrate
at that successor, including the one with the transform of $F_P$.
Conversely, if the second centre of a pair is on the transform of
$F_P$, the first one was there too. The residual intersection with
the other branch components therefore decreases by $1+3=4$ at
every such pair, by the calculation in Lemma~\ref{pairs}. It cannot
decrease from six to zero. Thus $v=0$.

The discriminant of \eqref{binary} has degree $2q$. At any zero
of this discriminant the sextic on the ruling is a nonzero scalar
times the square of a cubic. Since $k$ is algebraically closed, the
cover splits at the generic point of this ruling. Neither blowups
at closed points nor normalization of the transformed covers change
this splitting at the generic point. The strict transform would
be split, a contradiction. Hence the discriminant has no zeros,
which proves the claim.

By \eqref{defect}, $4\Delta=10q+7\xi$, with $q,\xi$ nonnegative
integers. For $1\le\Delta\le5$ the only solution is
$(\Delta,q,\xi)=(5,2,0)$. This contradicts the claim.
\end{proof}

\subsection{A surface with defect six}\label{ss:gapexample}

Let $C_1$ be the smooth projective model of the curve
\begin{equation}\label{gapcurve}
              y^2=x^{12}+s^2,\qquad s=x^2-1 .
\end{equation}
The derivative of $x^{12}+s^2$ is $xs$ in characteristic three.
The polynomial $x^{12}+s^2$ is nonzero at each of $0,1,-1$,
so it is square-free. Hence
$g(C_1)=5$. The involution $\tau(x,y)=(-x,-y)$ has no fixed
point, since it exchanges the two points above each of $0$ and
$\infty$. Let $\pi_1\colon C_1\to C=C_1/\langle\tau\rangle$
be the quotient. It is \'etale and $B=g(C)-1=2$.

Let $D_1$ be the reduced divisor above $x=1$ and write
\[
        u=\frac{x-1}{x+1},\qquad h=y+s,\qquad
        \divisor(u)=D_1-\tau^*D_1.
\]
Write $I$ for the sum of the two points at infinity, and
$P_0=(0,1)$. Since $(y+s)(y-s)=x^{12}$ and both factors have
pole order six at each point at infinity,
$\divisor(h)=3A_1$ with $A_1=4P_0-2I$.
Choose a root $\lambda$ of $x^{12}+s^2$ and put $W_0=(\lambda,0)$.
The choices
\[
             G=2P_0-W_0,\qquad r=\frac{1}{(x-1)(x-\lambda)}
\]
give $2G=D_1+A_1+\divisor(r)$, since
$\divisor(x-\lambda)=2W_0-I$ and $\divisor(x-1)=D_1-I$. Set
\[
 \LL=\OO_{C_1}(G),\qquad
 \EE=(\pi_1)_*\LL,\qquad
 \mathcal N=\OO_C(-(\pi_1)_*D_1).
\]
We have $\pi_1^*\EE=\LL\oplus\tau^*\LL$ and
$\pi_1^*\mathcal N=\OO_{C_1}(-D_1-\tau^*D_1)$. In particular
$\deg\EE=1$ and $\deg\mathcal N=-2$.

The rational function $a_0=(u h r^3)^{-1}$ is a section of
$\LL^{\otimes6}\otimes\pi_1^*\mathcal N$ with zero divisor $D_1$.
Indeed
\[
       \divisor(a_0)+6G-D_1-\tau^*D_1=D_1 .
\]
In $\Sym^6(\LL\oplus\tau^*\LL)\otimes\pi_1^*\mathcal N$ take the
sum of this section in the first pure summand and its transform
in the second. The sum is invariant under the descent data, so it
defines a sextic in $|\OO_P(6)\otimes\varphi^*\mathcal N|$ on
$\varphi\colon P=\PP_C(\EE)\to C$. Denote its divisor by $M$.
Let $Q_\infty=\pi_1(\operatorname{Supp} I)$ be the common image
of the two points at infinity. The function $s$ on $C$ has divisor
$(\pi_1)_*D_1-2Q_\infty$. Thus $\mathcal N\simeq\OO_C(-2Q_\infty)$
and $M$ defines a double cover. The two coefficients have disjoint zero
divisors, whence $v=0$ and $q=3\deg\EE+\deg\mathcal N=1$.

We determine the singularities of $M$ after the \'etale pullback
to $C_1$. In the rational frames above, the ratio of the coefficients is
\[
  f_0=\frac{a_0}{\tau^*a_0}
   =u^{-2}\frac{\tau^*h}{h}\left(\frac{\tau^*r}{r}\right)^3.
\]
Changing the two frames of the summands multiplies this ratio by
a sixth power, leaving its logarithmic differential unchanged.
Differentiating \eqref{gapcurve} gives $\dx h/h=2x\,\dx x/y$, so
\begin{equation}\label{gapdiff}
 \frac{\dx f_0}{f_0}=\frac{2\,\dx x}{s}+\frac{2x\,\dx x}{y}
                     =\frac{2(y+xs)\,\dx x}{sy}.
\end{equation}
This differential has four simple poles on $D_1+\tau^*D_1$.
There are no other poles, since $\dx x/y$ and $x\,\dx x/y$ are
regular on $C_1$ and $\dx x/s$ is regular above infinity. The identity
\[
                   (y+xs)(y-xs)=(x^2+1)^6
\]
gives two zeros of order six at $x^2=-1$, $y=-xs$. At both points
$x$ is a local coordinate up to translation and $sy\ne0$. These
zeros account for the full zero divisor since $2g(C_1)-2=8$.

At a zero of either coefficient the sextic defines a smooth branch,
as the coefficient has a simple zero and the other is a unit. At
any other point both coefficients in local frames are units, with
ratio $f_{\rm loc}$. The equation on a suitable affine chart is $z^6=-f_{\rm loc}$,
so the two formal sheets have equations $z^3=\pm\sqrt{-f_{\rm loc}}$. The derivative
of either right hand side has the same order as \eqref{gapdiff}.
Thus each sheet is smooth away from the two zeros of
\eqref{gapdiff}. At either zero, removing cube terms leaves first
exponent seven on each sheet. The two base points are exchanged by
$\tau$. Downstairs $M$ therefore has exactly two singularities, both
on the same ruling, with completed equations $z^3=t^7$.

The divisor $M$ is smooth outside these points and is reduced.
Its defining section has odd valuation along each branch component
in a local frame, so the double cover is integral. It is normal by
the criterion in \S\ref{ss:ruled}. The initial multiplicities are
at most three, so the calculations of
\S\S\ref{ss:resolution}--\ref{ss:defect} apply directly. Each singularity contributes one pair. With $n=2$, $B=2$
and $q=1$ the calculation of \eqref{surface3} gives
\[
                     \Ksq=16,\qquad\ch=1,\qquad c_2(S)=-4 .
\]
The same Riemann--Roch argument as in \S\ref{ss:ex3} proves general
type. This surface has $\Delta=6$, completing the proof of
Theorem~\ref{gap}.

\section{Integral fibres and equality}\label{s:integral}

We turn to the remaining characteristics, $p=2$ and $p\ge5$.
Let $S$ be minimal of general type with $c_2(S)<0$, and let
$f\colon S\to C$ be its Albanese fibration. We continue to write
$B=b-1$. A purely inseparable base change followed by normalization
turns a fibration with integral fibres into a ruled surface. In
the case $2g=p-1$ the resulting map has degree $p$, and its
foliation determines $K_S^2$.

\begin{lem}\label{ruled}
Suppose that all closed fibres of $f$ are integral. There is a smooth
projective curve $C'$ with a purely inseparable map
$\tau\colon C'\to C$ of degree $p^a$ such that the normalization $Y$
of $S\times_C C'$ fits into a commutative diagram
\[
\begin{array}{ccc}
  Y&\xrightarrow{\ h\ }& S\\
  {\scriptstyle\pi}\downarrow &&\downarrow{\scriptstyle f}\\
  C'&\xrightarrow{\ \tau\ }& C .
\end{array}
\]
Here $\pi$ is a $\PP^1$-bundle, $h$ is a finite universal homeomorphism
of degree $p^a$, and $h$ maps each closed fibre birationally to the
corresponding fibre of $S$. In particular
\[
                       c_2(S)=-4B .
\]
For $p\ge5$ and $g=(p-1)/2$, we can take $a=1$.
\end{lem}
\begin{proof}
For $a\ge1$, let $C'$ correspond to $K'=K^{1/p^a}$, so that $\tau$
is an iterate of the relative Frobenius, with the appropriate twist
over $k$. In particular $g(C')=b$. For $a$ large enough the
normalization of $(F_\eta)_{K'}$ is geometrically normal. Indeed, normalize
over the perfect closure of $K$. The resulting finite birational map
from a smooth curve descends to a finite stage by finite presentation.
Finiteness and smoothness descend by faithful flatness, and birationality
can be checked on the open subset where $\gf$ is smooth. The normalized
curve has genus zero since its geometric fibre is the normalization
of $\bF$. In the last case of the lemma use Lemma~\ref{cusps}.

The fibre product is integral by flatness and geometric integrality
of $\gf$. Normalization is finite, and its composite $h$ with projection
has degree $p^a$ by the same geometric integrality. For an affine
open of $S$ with coordinate ring $A_0$, every element in the
corresponding ring of $Y$ has $p^a$-th power in $\operatorname{Frac}(A_0)$
and is integral over $A_0$. Its $p^a$-th power therefore belongs
to $A_0$ by normality. This makes $h$ radicial, hence a universal
homeomorphism.

A closed fibre of $\pi$ is topologically irreducible. The original
fibration is smooth at the generic point of each closed fibre, since
the fibre is integral over the perfect field $k$. On this smooth
locus the base change is normal. Thus the new fibre is generically
reduced and maps birationally to the old one. As $Y$ is a normal
surface, it is Cohen--Macaulay, and its Cartier fibres have no embedded
points. Hence every closed fibre of $\pi$ is integral. Normalization
commutes with localization at the generic point of $C'$, and $\pi$
is flat since $Y$ is integral and dominates the smooth curve $C'$.
The closed fibres therefore have arithmetic genus zero. They are
smooth rational curves, so $\pi$ is smooth.
Its generic conic has a rational point by Tsen's theorem. The resulting
section extends by properness, and its degree-one line bundle on the
fibres realizes $Y$ as a projective bundle. Finally the invariance of
\'etale cohomology under universal homeomorphisms and the projective
bundle formula give $c_2(S)=c_2(Y)=4-4b$.
\end{proof}

\begin{prop}\label{eq2}
For $p=2$, equality $\Ksq=32\ch$ holds if and only if $g=2$ and all
closed fibres of $f$ are integral.
\end{prop}
\begin{proof}
We give the genus-two criterion of \cite[Proposition 4.5]{GSZ}
in terms of integral fibres. By Lemma~\ref{ruled} an integral
fibre of genus two in this situation is singular and rational. By Corollary~\ref{smallreduction} equality forces
$g=2$ and both inequalities in $12\ch\ge \Ksq-4B\ge3\Ksq/8$
are equalities. In particular all fibres are irreducible by
Lemma~\ref{betti}. If a fibre is $rD_0$ with $D_0$ integral, then
$D_0^2=0$ and $rK_S\cdot D_0=2$. By adjunction $K_S\cdot D_0$ is
even, so $r=1$.

Conversely assume $g=2$ and all closed fibres integral. Cohomology
and base change give a locally free $R^1 f_*\OO_S$ and a surjection
$f^*E\to\omega_{S/C}$, using global generation on each integral
Gorenstein fibre. The relative canonical map $\nu\colon S\to P=\PP_C(E)$ is finite of degree
two, since it is so on the fibres. We have
$\omega_{S/C}=\nu^*\OO_P(1)$. Thus $K_{S/C}^2=2\chi_f=2(\ch-B)$. By
Lemma~\ref{ruled}, \eqref{relative} and \eqref{chiF} we get
$12\ch=\Ksq-4B=2\ch+2B$. This gives $\Ksq=32\ch$.
\end{proof}

\subsection{A height-one quotient}\label{ss:height}

We recall the facts on inseparable maps used below. A rank-one
$1$-foliation on a smooth surface $Y$ is a saturated rank-one
subsheaf $\FF\subset T_{Y/k}$ closed under brackets and $p$-th
powers of derivations. It is regular if it is a line subbundle.
Such foliations correspond to finite purely inseparable maps
$h\colon Y\to S$ of degree $p$ with $S$ normal and
$k(Y)^p\subset k(S)$. The correspondence is given by the invariant
functions in one direction and by $\FF=T_{Y/S}$ in the other.
The quotient is smooth exactly when the foliation is regular.
In that case
\begin{equation}\label{fol-adj}
                 K_Y\sim h^*K_S+(p-1)c_1(\FF).
\end{equation}
See Rudakov and Shafarevich \cite{RS} and
\cite[Lemma 2.37, Theorem 2.39 and Proposition 2.41]{Pos}.
For clarity, at a closed point choose parameters $u,v_0$ such that
a local generator $\delta$ of the regular foliation can be scaled to
satisfy $\delta(u)=1$. Since $\delta^p$ is a multiple of $\delta$,
evaluation at $u$ gives $\delta^p=0$. Put
\[
                 v=\sum_{j=0}^{p-1}\frac{(-u)^j}{j!}\delta^j(v_0).
\]
Then $\delta(v)=0$ and $v\equiv v_0\bmod u$. In these parameters
the map on completed local rings is $k[[u^p,v]]\subset k[[u,v]]$.
Indeed the invariant functions are the kernel of $\delta$, and
completion over the quotient commutes with this kernel since $h$
is finite and $\delta$ is linear over the invariants.
See also \cite[Lemma 2.18]{Pos}. In particular $dh$ has kernel $\FF$
also on tangent spaces.

\begin{lem}\label{tangency}
Let $\pi\colon Y\to C'$ be a $\PP^1$-bundle over a smooth projective
curve of genus $b\ge2$, and $h\colon Y\to S$ a smooth-surface
quotient as in \eqref{fol-adj}. Suppose the zero divisor of
$\FF\to\pi^*T_{C'/k}$ is a section $\Gamma$. For a ruling $F'$ put
$B=b-1$. Then
\begin{equation}\label{heightform}
 \Gamma^2=-B,\qquad
 h^*K_S\equiv(p-3)\Gamma+(2p-1)B F',\qquad
 pK_S^2=(p-3)(3p+1)B .
\end{equation}
\end{lem}
\begin{proof}
The projection of the foliation identifies
$\FF=\pi^*T_{C'/k}(-\Gamma)$.
Along $\Gamma$ the line subbundle $\FF$ is vertical. Its restriction
is therefore isomorphic to $T_{Y/C'}|_\Gamma$, which is the normal
bundle $N_{\Gamma/Y}$ since $\Gamma$ is a section. Thus
\[
 N_{\Gamma/Y}^{\otimes2}\simeq T_{C'/k},
\]
identifying $\Gamma$ with $C'$. This gives $\Gamma^2=-B$.
The formula for the canonical divisor of the ruled surface gives
$K_Y\equiv-2\Gamma+B F'$. Substitution in \eqref{fol-adj} gives the
middle assertion. Squaring it gives the last one.
\end{proof}

\begin{prop}\label{eqbig}
For $p\ge5$, equality in \eqref{boundlarge} holds if and only if
$g=(p-1)/2$ and every closed fibre of $f$ is integral.
\end{prop}
\begin{proof}
Equality implies $g=(p-1)/2$ by Proposition~\ref{large}, and
$c_2(S)=-4B$ by the inequalities preceding \eqref{boundlarge}. All fibres are irreducible by
Lemma~\ref{betti}. By Lemma~\ref{cusps} the closure in $S$ of the
non-smooth point of $\gf$ meets every fibre in degree $p$. The
multiplicity of any fibre therefore divides both $p$ and
$K_S\cdot F=p-3$, so is one.

Conversely apply Lemma~\ref{ruled} with $a=1$. The morphism $h$
has height one, and $\FF=T_{Y/S}$ is a regular foliation. A ruling
$F'$ of $Y$ maps birationally onto a fibre of $S$, so by
\eqref{fol-adj}
\[
      -2=K_Y\cdot F'=p-3+(p-1)\deg(\FF|_{F'}).
\]
Consequently the projection $\FF\to\pi^*T_{C'/k}$ on each ruling
is a map of line bundles of degrees $-1$ and zero. It is not identically
zero on any ruling. Otherwise $dh$ would kill the tangent of the ruling
at its generic point, contrary to birationality. Its zero scheme meets
each ruling in length one. This effective Cartier divisor is finite
over $C'$ and has no embedded points, so it is flat of degree one
and hence is a section. Lemma~\ref{tangency}
gives $\Ksq=L_p B$, and Lemma~\ref{ruled} gives $c_2(S)=-4B$.
These two identities prove equality.
\end{proof}

\subsection{Numerical consequences of equality}

For $p=2$, the identities $12\ch=\Ksq-4B$ and $\Ksq=32\ch$
give $B=5\ch$. If $p\ge5$, then
\[
       p\Ksq=(p-3)(3p+1)B,\qquad 12\ch=\Ksq-4B .
\]
In particular $p\mid B$, since $(p-3)(3p+1)\equiv-3\bmod p$.
Substituting $B=pa$ gives the last line of \eqref{triples}.
Together with \S\ref{ss:ex3} this proves the necessity of the
list in Theorem~\ref{numbers}.

\section{Double covers in the remaining characteristics}\label{s:examples}

We give explicit double covers for $p=2$ and $p\ge5$. The base
curve and the coordinates near its point at infinity can be
described uniformly. As before $B=g(C)-1$.

\subsection{The base curves and the double-cover formulas}

Let $d$ be a positive integer prime to $p$, and let $C$ be the
smooth projective model of
\begin{equation}\label{AS}
                       y^p-y=x^d .
\end{equation}
The function $x$ gives a finite \'etale cover of the affine line
away from infinity. If a place over infinity has ramification
index $e_0$, then $p\ord(y)=-e_0d$, so $p\mid e_0$. As the
extension has degree at most $p$, the equation is irreducible,
there is a unique point $P_\infty$ above infinity, and
\[
             \ord_\infty(x)=-p,\qquad \ord_\infty(y)=-d.
\]
In each case below we give a uniformizer $t$ at $P_\infty$ such
that $\alpha=x-t^{-p}$ has positive order $s$ prime to $p$.
Then $\dx x=\dx\alpha$ has divisor $(s-1)P_\infty$ and $2B=s-1$.
We use two open sets on $C$, the complement of $P_\infty$ and a
neighbourhood of $P_\infty$ on which $t$ is regular and has no other
zero. We may shrink the latter to ensure regularity of the stated
coefficients.

The variables $u,u'$ below are affine coordinates on two trivial
projective line bundles. The indicated affine linear changes of
coordinate glue them to a ruled surface $P$ with section $\Sigma_1$
at infinity. We denote a ruling by $F_P$. For an equation
$w^2=G(u)$ with $\deg_u G\le2l$ the complementary chart is given by
\[
       v=1/u,\qquad z=w/u^l,\qquad z^2=v^{2l}G(1/v).
\]
We use the same convention in the primed coordinates. In odd
characteristic we equivalently homogenize $G$ to degree $2l$.
In these coordinates the changes of $w$ specify the gluing of
the double cover. In particular a change $u=A_0u'+B_0$,
$w=C_0w'$ with $A_0,C_0$ units extends across infinity since
$z=C_0(A_0+B_0v')^{-l}z'$ there.

For a finite flat double cover $\sigma\colon S_0\to P$, write
$\OO_P(-L)=\sigma_*\OO_{S_0}/\OO_P$. In every characteristic we have
\begin{equation}\label{double}
 \omega_{S_0}\simeq\sigma^*(\omega_P\otimes\OO_P(L)),\qquad
 \chi(\OO_{S_0})=2\chi(\OO_P)+\tfrac12 L\cdot(K_P+L).
\end{equation}
Indeed, in a local basis $1,w$ of the algebra, the functional
extracting the coefficient of $w$ generates the dual as a module
over the algebra. Pairing with $1,w$ gives a matrix with determinant
$-1$. A change $w'=aw+b_0$ multiplies this functional by $a^{-1}$,
giving the asserted dualizing sheaf by finite duality. The second
formula is Riemann--Roch applied to $\OO_P(-L)$.

\subsection{Characteristic two}\label{ss:ex2}

On the chart $S_0\ne0$, the equation in \cite[\S4.3.3, (20)]{GSZ}
takes the form $w^2=u^5+x$ for $u=T_0/S_0$ and $w=Y_0/S_0^3$.
We use this affine equation over a family of Artin--Schreier
curves and give the transitions at infinity explicitly.
For $a\ge1$ put $p=2$, $d=10a+3$. We have
\[
 t=x^{5a+1}/y,\qquad \alpha=x-t^{-2}=y/x^{10a+2},\qquad
 \ord_\infty(\alpha)=10a+1,\qquad B=5a .
\]
Put $l=3$. The equations and changes of coordinate are
\[
 w^2=u^5+x,\qquad w'^2=u'^5+\alpha/t^{10a},\qquad
 u'=u/t^{2a},\qquad w'=(w-t^{-1})/t^{5a}.
\]
On the complementary charts we have
\[
 z^2=v+xv^6,\qquad v'=t^{2a}v,\qquad z'=t^a z-t^{a-1}v^3 .
\]
These charts define a finite flat double cover $S\to P$. The
function $u^5+x$ has odd pole order on the generic ruling, so the
cover is integral. On the first affine chart smoothness follows
from $\dx x\ne0$. On the second, $\alpha/t^{10a}$ is a parameter
at $P_\infty$. On each complementary chart the derivative of the
right hand side with respect to $v$ or $v'$ is one.

The transition for $v$ gives $\Sigma_1^2=2a$, since the conormal
bundle has degree $-2a$. The transition $z=w/u^3$ gives
$L\cdot F_P=3$. On the zero section, disjoint from $\Sigma_1$,
the transition of $\OO_P(-L)$ is $w'\equiv t^{-5a}w$ modulo
$\OO_P$, so its degree there is $5a$. Hence
\[
 L\equiv 3\Sigma_1-5a F_P,\qquad K_P+L\equiv\Sigma_1+7a F_P .
\]
The latter class has positive square and positive intersection with
every curve, by effectivity of $\Sigma_1$ and $\Sigma_1^2>0$.
Thus $K_S$ is ample. Formula~\eqref{double} gives
\[
 \Ksq=2(\Sigma_1+7a F_P)^2=32a,\qquad
 \ch=-10a+\tfrac12(3\Sigma_1-5a F_P)\cdot(\Sigma_1+7a F_P)=a .
\]

\subsection{Raynaud double covers for odd primes at least five}

For Raynaud's construction \cite{Ray}, write $\pi\colon P\to C$,
$\sigma\colon S\to P$ and $\Sigma=\Sigma_1+\Sigma_2$ the branch
divisor of $\sigma$.
Let $p\ge5$, $d=pr-1$ for $r\ge1$, and $h=(p-1)r-2$.
Then $h$ is positive and even, and
\[
 t=y/x^r,\qquad
 \alpha=x-t^{-p}=t^{1-p}x^{r+1-pr},\qquad
 \ord_\infty(\alpha)=ph+1,\qquad 2B=ph .
\]
For $l=(p+1)/2$ take
\[
 w^2=u^p-x,\qquad w'^2=u'^p-\alpha/t^{ph},\qquad
 u'=(u-t^{-1})/t^h,\qquad w'=w/t^{ph/2}.
\]
The branch consists of $\Sigma_1$ and a disjoint horizontal divisor
$\Sigma_2$ of relative degree $p$. The latter is smooth by $\dx x\ne0$ on the
affine base and $\ord_\infty(\alpha/t^{ph})=1$ at infinity. These
reduced branch components give a smooth integral double cover.
Since $v'\equiv t^h v$ modulo $v^2$ on the overlap, $\Sigma_1^2=h$.
Disjointness of the two branch components implies
\[
 2L\equiv(p+1)\Sigma_1-ph F_P,\qquad
 K_P+L\equiv\frac{p-3}{2}\Sigma_1+\frac{(p+2)h}{2}F_P .
\]
The latter is ample by the same intersection test as above. By
\eqref{double} we obtain
\[
       \Ksq=\frac{h(p-3)(3p+1)}2,\qquad
       \ch=\frac{h(p^2-4p-1)}8 .
\]
All fibres are integral, so $l(f)=0$. Substituting
$2(b-1)=ph$ into \eqref{relative} and \eqref{chiF} gives
\[
 K_{S/C}^2=-\frac{(p-1)(p-3)}p(b-1),\qquad
 \chi_f=-\frac{(p-1)^2}{4p}(b-1).
\]
These values give equality in both \eqref{xiaogoal} and
\eqref{boundlarge}.\footnote{The absolute invariants agree with
\cite[Proposition 3.1]{Gu}. The factors in $\ch$, $K_{S/C}^2$
and $\chi_f$ differ from those printed in \cite[p.~626]{GSZ}.}
This family realizes $a=h/2$ in \eqref{triples}. The next
construction gives every $a\ge1$.

\begin{proof}[Proof of Theorems \ref{main} and \ref{equality}]
Section~\ref{s:three} proves both assertions in characteristic
three. For the remaining primes the upper bounds follow from
Corollary~\ref{smallreduction} and \eqref{boundlarge} when
$c_2(S)<0$, and from \eqref{noether} otherwise. The examples
in this section attain the bounds. Since $K_p>12$ and $\ch>0$,
equality forces $c_2(S)<0$. Propositions~\ref{eq2} and
\ref{eqbig} give the remaining criteria.
\end{proof}

\begin{rem}
The optimal constants are unchanged over an arbitrary field of
characteristic $p$ for smooth projective geometrically integral
surfaces of general type. The inequality follows by base extension
to an algebraic closure. The examples of \S\ref{ss:ex3} and of
this section are defined over the corresponding prime fields.
\end{rem}

\section{Quotients with prescribed base genus}\label{s:nonhyp}

Throughout this section $p\ge5$ and $a$ is an arbitrary positive
integer. We construct a surface with the third triple of
\eqref{triples}. When $p\ge7$ the geometric generic fibre has no
degree two map to a line. This last condition will concern the
singular curve itself. Its normalization is a projective line.
The absence of a degree two map distinguishes these examples
from the Raynaud surfaces of \S\ref{s:examples}.
For the geometry of fibrations by singular canonical curves of
genus $(p-1)/2$, see St\"ohr~\cite{Sto}.

\subsection{A logarithmic differential}\label{ss:log}

\begin{lem}\label{logdiff}
There are a smooth projective connected curve $C'$ of genus $pa+1$
and a rational function $H$ on $C'$ such that
\[
       \alpha=\frac{\dx H}{H},\qquad
       \divisor(\alpha)=2p(P_1+\cdots+P_a)
\]
for distinct points $P_i$. Moreover $H$ can be chosen to be a unit
at each $P_i$ with $\ord_{P_i}(H-H(P_i))\ge 2p+1$.
\end{lem}
\begin{proof}
Choose an ordinary elliptic curve $J'$ over $k$ and let $\tau$ be
translation by a nonzero point of order two. Ordinary elliptic curves
exist since only finitely many $j$-invariants are supersingular
\cite[Chapter V, \S4]{Sil}. The quotient $J=J'/\langle\tau\rangle$
is ordinary, since the isogeny has degree prime to $p$. On $J$ choose
a nonzero point $Q$ of order $p$ and a function $H_0$ with
$\divisor H_0=p(Q)-p(0_J)$. The differential $\dx H_0/H_0$ is
regular because all orders of $H_0$ are multiples of $p$. It is
nonzero since otherwise $H_0$ would be a $p$-th power and
$(Q)-(0_J)$ would be principal. Hence it has no zeros.

Choose $a$ disjoint two-point orbits $\{A_i,\tau A_i\}$ on $J'$
away from the inverse images of $Q$ and $0_J$. The divisor
\[
              2\sum_{i=1}^a\big((A_i)-(\tau A_i)\big)
\]
is principal, since each difference has order two in $\operatorname{Pic}^0(J')$.
Let $\varphi$ have this divisor. Its product with $\tau^*\varphi$
is a nonzero constant. Scaling $\varphi$ we can arrange that
$\tau^*\varphi=\varphi^{-1}$.

Put $N=2p+1$ and take the smooth projective model $W$ of the cover
$\gamma^N=\varphi$ of $J'$. The valuation $2$ at $A_1$ is coprime to
$N$, so the extension has degree $N$. The cover is totally and tamely
ramified at the chosen $2a$ points and \'etale elsewhere.
The involution $\tau$ lifts to $W$ by $\gamma\mapsto\gamma^{-1}$.
This lift is fixed-point-free since $\tau$ is. It conjugates the
automorphism $\gamma\mapsto\zeta\gamma$ to its inverse for a primitive
$N$-th root $\zeta$. Thus $W\to J$ is a dihedral cover of degree $2N$.
Let $C'$ be the quotient by the lift of $\tau$. The induced map $\psi\colon C'\to J$ has
degree $N$. Both vertical maps in the diagram
\[
\begin{array}{ccc}
 W&\longrightarrow&J'\\
 \downarrow &&\downarrow\\
 C'&\xrightarrow{\ \psi\ }&J
\end{array}
\]
are \'etale of degree two. Hence $\psi$ has just $a$ ramification
points $P_i$, each of index $N$. Riemann--Hurwitz gives
$2g(C')-2=a(N-1)=2pa$. Pulling back $H_0$ to $H$ on $C'$
gives all the assertions, the last one by total ramification.
\end{proof}

\subsection{A regular foliation}\label{ss:regfol}

Let $L'=k(C')$. Write $\partial$ for the rational vector field dual
to $\alpha$, so $\partial(H)=H$. On the field $L'(x)$ consider
\begin{equation}\label{D0}
 P(x)=x(x-1)(x-3),\qquad
 \mathcal D=\partial+P(x)\frac{\partial}{\partial x},
 \qquad \partial(x)=0 .
\end{equation}
Here the first summand is the extension of the vector field on $C'$
that kills the indeterminate $x$.

\begin{lem}\label{regular}
There is a $\PP^1$-bundle $\pi\colon Y\to C'$ with function field
$L'(x)$ on which $\mathcal D$ generates a regular $1$-foliation
$\FF$ after saturation. The zero scheme of the projection
$\FF\to\pi^*T_{C'/k}$ is the section $\Gamma$ at infinity, with
multiplicity one.
\end{lem}
\begin{proof}
Set
\[
 R(x)=\frac{x^2(x-3)}{(x-1)^3}.
\]
Logarithmic differentiation gives $P(x)R'(x)=6R(x)$.
In particular $\mathcal D(H)=H$ and $\mathcal D(R)=6R$.
The differentials of $H$ and $R$ are independent since neither
$\dx H$ nor $R'$ is zero. The derivation $\mathcal D^p-\mathcal D$
annihilates both, so $\mathcal D^p=\mathcal D$. This proves
$p$-closedness of the rational line spanned by $\mathcal D$.
Indeed $(u\mathcal D)^p-u^p\mathcal D^p$ is a multiple of
$\mathcal D$ for every rational function $u$.

Away from the points $P_i$ use the trivial projective bundle with
coordinate $x$. Near a point $P_i$ choose a parameter $t$ and write
$\alpha=t^{2p}\eta\,\dx t$ with $\eta$ a unit. Use the coordinate
$x_1=t^p x$ on the new chart. These changes of coordinate define $Y$.
Since $\mathcal D(t^p)=0$, the derivation
$\delta=t^{2p}\eta\mathcal D$ satisfies
\[
   \delta(t)=1,\qquad
   \delta(x_1)=\eta x_1(x_1-t^p)(x_1-3t^p).
\]
It generates a subbundle on the finite chart. At infinity use
$z=1/x_1$. A generator there is
\[
 z\delta=z\frac{\partial}{\partial t}
         -\eta(1-t^p z)(1-3t^p z)\frac{\partial}{\partial z}.
\]
This is nonzero along $z=0$, and its projection to the base vanishes
there simply. Away from the $P_i$ the same computation applies with
$\alpha=\eta\,\dx t$, $x_1=x$ and the factors $t^p$ replaced by $1$.
These generators define a line subbundle. Its saturation and
$p$-closedness at the generic point imply $p$-closedness everywhere.
\end{proof}

\begin{prop}\label{quotient}
The surface $S=Y/\FF$ is smooth and has ample canonical divisor.
Write $h\colon Y\to S$ for the quotient map. The Albanese fibration of $S$ is the induced map
$f\colon S\to C=(C')^{(p)}$. Its fibres are integral and have
arithmetic genus $(p-1)/2$. Moreover
\begin{equation}\label{achieved}
       \Ksq=(p-3)(3p+1)a,\qquad c_2(S)=-4pa,\qquad
       \ch=\frac{p^2-4p-1}{4}a .
\end{equation}
\end{prop}
\begin{proof}
By the correspondence in \S\ref{ss:height} the surface $S$ is smooth
and $h$ is finite radicial of degree $p$. The relative Frobenius
of $Y/k$ factors through $h$, with the second map $S\to Y^{(p)}$
finite. Thus $S$ is projective. Composing the second map with
$\pi^{(p)}$ gives $f$, and $fh=F_{C'/k}\pi$.

By Lemmas~\ref{regular} and \ref{tangency}, with $B=pa$, we have
\[
          h^*K_S\equiv(p-3)\Gamma+(2p-1)B F' .
\]
This divisor intersects $\Gamma$ in $(p+2)B$ and a ruling $F'$ in
$p-3$. It has positive intersection with every other horizontal curve
since $\Gamma$ is effective. Its square is positive by
\eqref{heightform}, so $K_S$ is ample by the Nakai--Moishezon
criterion and finiteness of $h$. The same formula gives $\Ksq$.
Invariance of \'etale cohomology under $h$ gives $c_2(S)=-4B$,
and \eqref{noether} proves the last equality of \eqref{achieved}.

For each closed fibre $F$ of $f$ we have $h^*F=pF'$.
It is topologically irreducible since $h$ is a universal homeomorphism.
The projection formula gives $K_S\cdot F=p-3$. Its multiplicity
divides both $p$ and $p-3$, hence is one. The fibre is Cartier on
a smooth surface and so has no embedded points. This proves
integrality, and adjunction gives the arithmetic genus. Since
$h_*h^*F=pF$, the map $F'\to F$ is birational and is the
normalization.

For the generic fibre let $M=k(S)$ and $K=k(C)=(L')^p$.
The derivation is nonzero on $L'$ and $[L'(x):M]=p$. It follows
that $M L'=L'(x)$ and
\[
                   M\otimes_K L'\simeq L'(x).
\]
Thus the generic fibre becomes integral and birational to a line
over $L'$, and is geometrically integral. More explicitly the map
from the generic ruling to $(F_\eta)_{L'}$ is finite birational and stays
so on the dense open where it is an isomorphism. Flat base extension
to $\kk$ preserves the injection of the structure sheaf into the
finite direct image from the line. The same description of the
normalization therefore holds for $\bF$.

Finally $f_*\OO_S=\OO_C$ by Stein factorization. Every map to an
abelian variety is constant on each closed fibre, since it is constant
after pullback to the normalization $\PP^1$. Let $Z$ be the reduced
image of $S$ in the product of $C$ with the abelian variety.
The projection $\gamma\colon Z\to C$ is proper and quasi-finite,
hence finite. The inclusions
$\OO_C\subset\gamma_*\OO_Z\subset f_*\OO_S=\OO_C$ show that
$\gamma$ is an isomorphism. Thus every such map factors through $C$,
and $f$ is the Albanese fibration.
\end{proof}

\subsection{Degree two maps on the fibres}\label{ss:degree2}

The following computation distinguishes the general and special
fibres of Proposition~\ref{quotient}.

\begin{prop}\label{nonhyp}
Suppose $p\ge7$. The geometric generic fibre and all closed fibres
except those over the images of $P_1,\ldots,P_a$ admit no finite
degree two map to a projective line. Each of the $a$ exceptional
fibres admits such a map.
\end{prop}
\begin{proof}
Let $G$ be one of the geometric fibres and let $\Omega$ be its
algebraically closed ground field. The normalization of $G$ is a
line by Proposition~\ref{quotient}. The only singular point is the
image of infinity. Indeed away from $\Gamma$ the normalized generator
of the foliation has $\delta(t)=1$ for a base parameter $t$.
At a closed point use $u=t$ in the local construction of
\S\ref{ss:height}. The completed local ring of $S$ is $k[[t^p,v]]$,
and a parameter of $C$ pulls back to $t^p$. Thus $f$ is smooth away
from $h(\Gamma)$, which also proves the assertion for the geometric
generic fibre. There is just one point over infinity, and the
genus formula gives
\begin{equation}\label{delta}
 \delta_\infty=\dim_\Omega\big(\Omega[[w]]/\widehat{\OO}_{G,\infty}\big)
              =(p-1)/2 ,
\end{equation}
where $w$ is a local parameter on the normalization. We use the
inclusion of completed local rings induced by the finite normalization.

First consider the geometric generic fibre or a closed fibre away
from the images of the $P_i$. Use $w=1/(x-1)$ at infinity.
The rational function $R(x)/H^6$ is invariant by \eqref{D0}.
For a closed fibre under consideration we may multiply $H$ locally
by a $p$-th power so that it is a unit at the base point. Indeed
all its orders are divisible by $p$, and this change preserves
$\dx H/H$. Thus the invariant function is regular near infinity
and descends there by the definition of the quotient. Restricting
to the fibre and multiplying by a scalar gives
\[
              U=1-R(x)=3w^2+2w^3\in\widehat{\OO}_{G,\infty}.
\]

Suppose there is a degree two map $G\to\PP^1_\Omega$. It is finite
flat, since $G$ is integral and the target is smooth. The trace
splitting gives a nontrivial involution of $G$, acting by $-1$ on
the trace-zero summand, also at the singular point. It lifts to
the normalization and fixes infinity. Hence it takes the form
$x\mapsto -x+b_0$ for some $b_0\in\Omega$, as $p\ne2$. Writing
$c=b_0-2$, we have
\[
 \sigma(w)=-\frac{w}{1-cw},\qquad
 \sigma(U)-U=(6c-4)w^3+(9c^2-6c)w^4+
                  (12c^3-12c^2)w^5+O(w^6).
\]
If $6c-4\ne0$, the local ring contains elements of orders two
and three. Otherwise $c=2/3$, the quartic coefficient vanishes
and the quintic coefficient is $-16/9\ne0$, giving orders two
and five. In either case $\delta_\infty\le2$. In fact products
of these elements realize at least all nonnegative even orders
and all odd orders from five onwards. Counting the missing orders
in the $w$-adic filtration up to the conductor gives the stated
bound. This contradicts \eqref{delta}.

Now take a fibre over the image of $P_i$ and use $w=1/x_1$ at
infinity. Set $s=t^p$ and $\lambda=(H(P_i)/H)^6$.
The rational function
\[
 \frac{1-\lambda R(x)}{s^2}
  =\frac{1-\lambda}{s^2}
    +\lambda\left(\frac{3}{(x_1-s)^2}
                    +\frac{2s}{(x_1-s)^3}\right)
\]
is invariant. It is regular at this point of $Y$ since
$\ord_{P_i}(1-\lambda)\ge 2p+1$ by Lemma~\ref{logdiff}.
Its restriction is $3w^2$. Also $w^p$ is invariant and regular
there. Thus
\[
 \Omega[[w^2,w^p]]\ \subset\ \widehat{\OO}_{G,\infty}\
                      \subset\ \Omega[[w]] .
\]
The first ring has colength $(p-1)/2$ in the last one, so equality
holds in the first inclusion by \eqref{delta}. In particular $w^2$
is regular in the local ring of $G$ at infinity. This also follows
directly by restricting the displayed invariant function. Elsewhere
$G$ is smooth. The rational function $w^2$ therefore gives a
morphism $G\to\PP^1_\Omega$ of degree two.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{numbers}]
The numerical restrictions were proved in \S\ref{ss:ex3}
and \S\ref{s:integral}. The constructions in \S\ref{ss:ex2}
and \S\ref{ss:ex3} attain the first two lines of \eqref{triples}
for all $a\ge1$. For $p\ge5$ use
Proposition~\ref{quotient} for every $a\ge1$ and
Proposition~\ref{nonhyp} for the last assertion.
\end{proof}

\section*{AI disclosure}

ChatGPT 6.3 Astra carried out most of the mathematical work and
wrote most of this paper. The author estimates that his own
original contribution amounts to less than 1\% of the work.
The author has checked the proofs, understands the contents of
the paper, and takes full responsibility for it.


\begin{thebibliography}{GSZ}
\bibitem[Gu]{Gu}
Y.~Gu, \href{https://doi.org/10.1112/S0010437X16007491}{\emph{On
algebraic surfaces of general type with negative $c_2$}},
Compos. Math. \textbf{152} (2016), 1966--1998.
All internal references to this paper follow the numbering of
\href{https://arxiv.org/abs/1412.0256v2}{arXiv:1412.0256v2}.

\bibitem[GSZ]{GSZ}
Y.~Gu, X.~Sun and M.~Zhou,
\href{https://doi.org/10.4171/JEMS/1183}{\emph{Slope inequalities and
a Miyaoka--Yau type inequality}}, J. Eur. Math. Soc. \textbf{25}
(2023), 611--632.

\bibitem[Hor]{Hor}
E.~Horikawa, \href{https://doi.org/10.2748/tmj/1178227542}{\emph{Notes on canonical surfaces}}, Tohoku Math. J.
(2) \textbf{43} (1991), 141--148.

\bibitem[Kon]{Kon}
K.~Konno, \href{https://doi.org/10.18910/11333}{\emph{A note on surfaces with pencils of nonhyperelliptic
curves of genus 3}}, Osaka J. Math. \textbf{28} (1991), 737--745.

\bibitem[Lan]{Lan}
A.~Langer, \href{https://doi.org/10.4007/annals.2004.159.251}{\emph{Semistable
sheaves in positive characteristic}}, Ann. of Math. (2) \textbf{159}
(2004), 251--276.

\bibitem[Lie]{Lie}
C.~Liedtke, \href{https://arxiv.org/abs/math/0702548}{\emph{Algebraic surfaces of general type with small
$c_1^2$ in positive characteristic}}, Nagoya Math. J. \textbf{191}
(2008), 111--134.

\bibitem[Mi]{Miy}
Y.~Miyaoka, \emph{On the Chern numbers of surfaces of general type},
Invent. Math. \textbf{42} (1977), 225--237.

\bibitem[Pos]{Pos}
Q.~Posva, \href{https://doi.org/10.1017/nmj.2025.10072}{\emph{On the
singularities of quotients by $1$-foliations}}, Nagoya Math. J.
\textbf{261} (2026), e6, 1--41.

\bibitem[Ray]{Ray}
M.~Raynaud, \emph{Contre-exemple au \textquotedblleft vanishing
theorem\textquotedblright\ en caract\'eristique $p>0$}, in
\emph{C.~P. Ramanujam---a tribute}, Tata Inst. Fund. Res. Stud.
Math. \textbf{8}, Springer, Berlin, 1978, 273--278.

\bibitem[RS]{RS}
A.~N.~Rudakov and I.~R.~Shafarevich,
\href{https://doi.org/10.1070/IM1976v010n06ABEH001833}{\emph{Inseparable
morphisms of algebraic surfaces}}, Math. USSR-Izv. \textbf{10}
(1976), 1205--1237.

\bibitem[Sch]{Sch}
S.~Schr\"oer, \href{https://doi.org/10.1090/S0002-9939-08-09712-8}{\emph{On
genus change in algebraic curves over imperfect fields}}, Proc. Amer.
Math. Soc. \textbf{137} (2009), 1239--1243.

\bibitem[SB]{SB}
N.~I.~Shepherd-Barron,
\href{https://doi.org/10.1007/BF01243913}{\emph{Geography for
surfaces of general type in positive characteristic}}, Invent. Math.
\textbf{106} (1991), 263--274.

\bibitem[Sil]{Sil}
J.~H.~Silverman,
\href{https://doi.org/10.1007/978-0-387-09494-6}{\emph{The arithmetic
of elliptic curves}}, 2nd ed., Grad. Texts in Math. \textbf{106},
Springer, Dordrecht, 2009.

\bibitem[St]{Sto}
K.-O.~St\"ohr,
\href{https://doi.org/10.1112/S0024611504014753}{\emph{On Bertini's
theorem in characteristic $p$ for families of canonical curves in
$\PP^{(p-3)/2}$}}, Proc. London Math. Soc. (3) \textbf{89}
(2004), 291--316.

\bibitem[SSZ]{SSZ}
H.~Sun, X.~Sun and M.~Zhou,
\href{https://doi.org/10.4310/AJM.2018.v22.n4.a5}{\emph{Remarks on
Xiao's approach of slope inequalities}}, Asian J. Math.
\textbf{22} (2018), no.~4, 691--703.

\bibitem[Ta]{Tate}
J.~Tate, \href{https://doi.org/10.1090/S0002-9939-1952-0047631-9}{\emph{Genus
change in inseparable extensions of function fields}}, Proc. Amer.
Math. Soc. \textbf{3} (1952), 400--406.

\bibitem[Xi]{Xiao}
G.~Xiao,
\href{https://doi.org/10.1007/BF01450841}{\emph{Fibered algebraic surfaces
with low slope}}, Math. Ann. \textbf{276} (1987), 449--466.

\bibitem[Ya]{Yau}
S.-T.~Yau,
\href{https://doi.org/10.1073/pnas.74.5.1798}{\emph{Calabi's conjecture
and some new results in algebraic geometry}},
Proc. Natl. Acad. Sci. USA \textbf{74} (1977), 1798--1799.
\end{thebibliography}
\end{document}